\documentclass[a4paper,11pt]{article}
\usepackage[margin=26mm,top=24mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,49,77}
\definecolor{accent}{RGB}{0,100,100}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,
  pdftitle={Induced matchings near the quarter threshold: Sharp surplus, bipartite graphs and the variance term},
  pdfauthor={Xidan Song},
  pdfsubject={Extremal graph theory; Zenodo DOI: 10.5281/zenodo.25564602},
  pdfkeywords={induced matchings, extremal graph theory, degree variance, bipartite graphs}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\makeatletter
\def\ps@research{\def\@oddhead{\small\color{ink}\textsc{Induced matchings}\hfil
\textit{The quarter threshold}}\let\@evenhead\@oddhead
\def\@oddfoot{\small\color{ink}\textsc{Preprint}\hfil\thepage}
\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[2]
\title{Induced matchings near the quarter threshold: Sharp surplus, bipartite graphs and the variance term}
\author{Xidan Song}
\date{23 December 2026}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{accent}\textbf{EXTREMAL GRAPH THEORY}\hfill
Preprint \quad 23 December 2026}\par
\noindent{\color{accent}\rule{\linewidth}{0.9pt}}\par
\vspace{4mm}
\noindent{\LARGE\bfseries\color{ink}Induced matchings near the quarter threshold\par}
\vspace{2mm}
\noindent{\large Sharp surplus, bipartite graphs and the variance term\par}
\vspace{4mm}
\noindent{\large\bfseries Xidan Song}\par
\vspace{1mm}
\noindent School of Computer Science, Wuhan University\par
\noindent{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\quad ORCID: \href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}}\par
\vspace{2mm}
\noindent{\small Zenodo DOI: \href{https://doi.org/10.5281/zenodo.25564602}{10.5281/zenodo.25564602}
\hfill MSC 2020: 05C35, 05C70, 05C07, 05C15}\par
\vspace{2mm}
\begin{abstract}
Consider a finite simple graph on $N$ vertices whose edges are
partitioned into $t$ induced matchings of $r$ edges each. For fixed
$1<c<2$ and $t\sim c\log_2 N$, we show that the largest attainable
limit of $(r-N/4)(\log_2 N)/N$ is $(2-c)/(4c^2)$, even for bipartite
graphs. The construction reweights a product of finite set systems.
At the endpoint, $t=2\log_2 N+O(1)$ and $r\ge N/4$ imply
$r-N/4=o(N/t^2)$. At $r=N/4$, writing $V$ for the variance of the
vertex degrees, we prove $t+V\le 2\log_2 N$ for bipartite graphs and
$t+(9/8)V\le 2\log_2(2N)$ for general graphs. In both bounds every
fixed variance coefficient below $4$ is valid for all sufficiently
large $t$, whereas $4$ itself fails for every $t\ge 10$. The optimal
coefficients valid for all $t$ remain open. We also obtain quantitative
gaps near the cube and its antipodal quotient and bounds for two
restricted classes of constructions.
\end{abstract}

\section{Questions and notation}

An $(r,t)$-Ruzsa--Szemer\'edi graph is a finite simple graph whose
edges split into $t$ matchings, each with $r$ edges, such that the
endpoints of each matching span exactly its own edges. We call a
matching a colour class. All logarithms are to base two except $\ln$.
Write $h_2(q)=-q\log q-(1-q)\log(1-q)$ with $0\log 0=0$. Means and
variances of degrees use a uniformly random vertex, including isolates.

Fox, Huang and Sudakov \cite{L} established logarithmic bounds at
$r=N/4$. Jin, Xiao, Li and Xiao \cite[Theorems 1.1 and 1.2]{JX}
proved $t+V/24\le2\log(2N)$, where $V$ is the variance of the
degrees, and classified equality in the bound on $t$.
We take up the three questions at the end of their preprint.
\begin{itemize}
\item Section~\ref{sec:interp} gives a two-layer construction, rules out
the endpoint $c=2$ and gives bounds just below one quarter. A second
construction attains the optimal surplus for every $1<c<2$
(Theorem~\ref{thm:sharp}).
\item Section~\ref{sec:quarter} removes the regularity assumption in
the bipartite problem and bounds the optimal general variance
coefficient between $9/8$ and $\log(21/2)$ (Theorem~\ref{thm:lattice}).
Theorem~\ref{thm:four} determines the asymptotic coefficient. We
use the first-separation method and scalar estimates of \cite{JX}.
\item Sections~\ref{sec:regular-gap} and~\ref{sec:even-gap} quantify
how far the order must exceed the cube or quotient bound in two
settings. The second result allows irregular degrees when $4\mid t$.
\item Section~\ref{sec:endpoint} finds local pairs of colours to
show that a surplus of order $N/t^2$ requires a gap of at least
order $(\log t)^{1/6}$ in the number of colours. For degrees
$t/2$ and $t/2+1$ we obtain the sharp order $\log t$.
\item Section~\ref{sec:restricted} shows why restricting the missing
colour or using only the two degrees above can prevent optimality.
At $c=3/2$ the mate condition gives exactly $0.0204968\ldots$,
and the two-degree restriction alone gives an upper bound of
$0.0515741\ldots$, compared with $1/18$ without restrictions.
\end{itemize}

\section{Interpolation across the quarter threshold}\label{sec:interp}

We answer the last question of Jin, Xiao, Li and Xiao \cite{JX},
motivated by the interpolation problem of Fox, Huang and Sudakov \cite{L}.
An $(r,t)$-graph here has its edges partitioned into $t$ induced
matchings of size $r$.
\begin{theorem}\label{thm:interp}
For a fixed $c\in(1,2]$, there are families of $(r,t)$-graphs with
$N\to\infty$,
\[
 t\sim c\log N,\qquad r-N/4=\Omega(N/\log N)
\]
if and only if $c<2$. The same range of $c$ holds if the graphs are
required to be bipartite.
\end{theorem}

\subsection{A bound for arbitrary colour class sizes}

Let the $t\ge1$ induced matchings have sizes $r_1,\ldots,r_t$ with
average $\bar r$. Write $m=2t\bar r/N$ for the mean degree,
$V$ for the degree variance, $\mu=m-t/2$ and $\mu_+=\max\{\mu,0\}$.
Take $B$ to be the graph itself if bipartite, with any bipartition,
and its bipartite double cover otherwise. In the cover each original
edge gives two edges of the same colour, and each colour still induces
a matching on its endpoints. The degree distribution is unchanged.
Write $M=|V(B)|$, $L=\log M\le\log N+1$ and $H_t=\sum_{i=1}^t1/i$.

\begin{theorem}\label{thm:all-early}
For every integer $u\ge1$,
\begin{equation}\label{eq:all-early}
 \frac{4m(2u-1+2\mu)+8V}{u(u+1)}
 \le 2L+4H_t\mu_+ + 2H_t\sqrt V .
\end{equation}
In particular, $u=1$ yields
\begin{equation}\label{eq:interpolation-var}
 t+2\mu(1+2m)+4\bigl(\sqrt V-H_t/4\bigr)^2
 \le 2L+4H_t\mu_++H_t^2/4.
\end{equation}
At $\bar r=N/4$ this gives
$t+4V\le 2L+2H_t\sqrt V$.
\end{theorem}

\begin{proof}
We use the first-separation count of \cite[Section 2]{JX}, with its
early rule at every step. Encode a vertex by its set of incident colours
on the left and the complement of this set on the right. Let $b_i$ be
the corresponding bits, $Y$ equal to $1$ on the left and $-1$ on the
right, $d$ the degree and $W=\sum_i b_i-t/2=Y(d-t/2)$.

The endpoints of any edge $e=vw$ share precisely its colour. A second
shared colour would violate inducedness. Thus the strings differ in
$h_e=2+t-d(v)-d(w)\ge1$ places, including the edge colour.
In a uniformly random order of the bits, count an edge if its colour is
the first of the differing bits. Its probability of being counted is
$1/h_e$. The expected count per vertex is
$C=M^{-1}\sum_e 1/h_e$. Since $(h-u)(h-u-1)\ge0$ for positive integers
$h$, we have $1/h\ge(2u+1-h)/(u(u+1))$. Moreover,
\[
 \frac1M\sum_e(2-h_e)
 =\frac1M\sum_v d(v)^2-\frac{tm}2=V+m\mu .
\]
As $|E(B)|=Mm/2$, this gives
\begin{equation}\label{eq:interp-charge}
 C\ge \frac{m(2u-1+2\mu)/2+V}{u(u+1)} .
\end{equation}

Independently choose a uniform vertex. Let $\mathcal F_k$ specify the
first $k$ indices in order and their bits at that vertex. At this
prefix let $p=\Pr(Y=1\mid\mathcal F_k)$, $y=2p-1$ and, for each
unexposed $i$, put
\[
 q_i=\mathbb E[b_i\mid\mathcal F_k],\qquad
 z_i=\tfrac12\operatorname{Cov}(Y,b_i\mid\mathcal F_k).
\]
If $i$ is next, the fractions of the prefix class available as the two
ends of counted edges are $pq_i+z_i$ and $(1-p)(1-q_i)+z_i$.
The matching condition bounds the count per vertex by the smaller of
these fractions, hence by $q_i(1-q_i)+z_i\le h_2(q_i)/4+z_i$.
Here $h_2$ is binary entropy, and $h_2(q)\ge4q(1-q)$ is the elementary
inequality in \cite[Lemma 3.1]{JX}.

The next index $I$ is uniform among the $s=t-k$ remaining indices.
The sum of the remaining bits differs from $W$ by a prefix-measurable
quantity. Thus, with $a_k=\mathbb E[y^2]=\mathbb E[yY]$,
\[
 2s\,\mathbb E z_I
 =\mathbb E[YW]-\mathbb E[yW]
 =\mu(1-a_k)-\mathbb E[(yY-a_k)(d-m)]
 \le \mu_+ +\tfrac12\sqrt V .
\]
Indeed $\operatorname{Var}(yY)=a_k-a_k^2\le1/4$. Averaging over the
vertex weights each prefix by its size divided by $M$. Summing the
conditional bit entropies gives the string entropy, at most $L$.
Consequently
\[
 C\le L/4+(H_t/2)(\mu_++\sqrt V/2).
\]
Together with \eqref{eq:interp-charge} this proves \eqref{eq:all-early}.
Completing the square gives \eqref{eq:interpolation-var}.
\end{proof}

\subsection{The upper endpoint and the range below one quarter}

For $m>0$, the inequality $d(v)+d(w)\le t+1$ on every edge implies
$2(m^2+V)\le (t+1)m$, so $\mu\le1/2$. In particular, if
$\bar r\ge N/4$, then \eqref{eq:interpolation-var} gives
\begin{equation}\label{eq:super-quarter}
 t(1+2\mu)\le 2\log N+O(1+H_t^2).
\end{equation}
Still assuming $\bar r\ge N/4$, for $t\sim c\log N$ with $c>0$ this implies
\[
 \limsup_{N\to\infty}\frac{(\bar r-N/4)\log N}{N}
 \le \frac{2-c}{4c^2},
 \qquad \text{since }\ \bar r-N/4=\frac{N\mu}{2t}.
\]
In particular $c=2$ is impossible in Theorem~\ref{thm:interp}.

The next consequence applies even when the matching sizes differ.
\begin{theorem}\label{thm:below-quarter}
Suppose $N\to\infty$ and
$\bar r\ge (N/4)(1-(\lambda+o(1))/\log N)$ with $0\le\lambda<1$.
Then
\[
 \limsup_{N\to\infty}\frac{t}{\log N}\le\frac{2}{1-\lambda}.
\]
For each fixed integer $u\ge1$ satisfying
$(2u-1)^2>4\lambda u(u+1)$, a further bound on the same limsup is
\begin{equation}\label{eq:below-u}
 \frac{2u(u+1)}{2u-1+\sqrt{(2u-1)^2-4\lambda u(u+1)}} .
\end{equation}
In particular, for $0\le\lambda<3/8$, taking $u=2$ gives
$4/(1+\sqrt{1-8\lambda/3})$. If $\bar r\ge N/4-o(N/\log N)$,
then $t\le(2+o(1))\log N$.
\end{theorem}

\begin{proof}
Fix $x>0$. If $t\ge s=\lfloor x\log N\rfloor$ along a subsequence,
keep only the $s$ largest classes, retaining all $N$ vertices including isolates. Their average is at least $\bar r$,
and they are still induced matchings. In the following calculation
$m,\mu,V$ refer to this subgraph with $s$ colours. We have
\[
 -\lambda x/2-o(1)\le\mu\le1/2,\quad
 m=s/2+O(1),\quad V\le m(1/2-\mu)=O(s).
\]
Thus the harmonic-number terms in \eqref{eq:all-early} are $o(s)$.
Applying that inequality and discarding the variance term on the left
gives $x(2u-1-\lambda x)\le u(u+1)$. Under the displayed discriminant
condition in the theorem, all $x$ just above \eqref{eq:below-u}
violate this inequality, proving the asserted bound.

For the first bound, apply Jensen's inequality to $1/h_e$ over the
edges. The mean of $h_e$ is $2-2\mu-2V/m\le2-2\mu$. Hence
$C\ge m/(4(1-\mu))$. The upper bound on $C$ in the previous proof
gives $m/(1-\mu)\le\log N+o(s)$, whence $x/(2+\lambda x)\le1$.
This precludes every $x>2/(1-\lambda)$.
\end{proof}

\subsection{A construction with paired colours}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:interp}]
Partition the $t=2b$ colours into $b$ pairs, where $b\ge2$. Write $i^*$
for the mate of $i$, $S^c$ for the complement in the colour set, and
$f(S)$ for the number of pairs entirely contained in $S$. For an
integer $0\le j<b/2$ take as vertices
\[
 \mathcal L=\{S:|S|=b,\ f(S)\le j\},\qquad
 \mathcal H=\{S:|S|=b+1,\ f(S)\le j\}.
\]
For each $i\in S$, give $S$ one neighbour of colour $i$ by the rule
\[
 F_i(S)=
 \begin{cases}
 (S^c\setminus\{i^*\})\cup\{i\},
   & S\in\mathcal L,\ f(S)=j,\ i^*\notin S,\\
 S^c\cup\{i\}, &\text{otherwise}.
 \end{cases}
\]
We verify that $F_i$ is an involution on vertices containing $i$.
A set in $\mathcal L$ with $f(S)=\ell$ misses exactly $\ell$ pairs.
Under the second rule it moves to $\mathcal H$ with $\ell$ full pairs
if $i^*\in S$ and $\ell+1$ otherwise. The latter is allowed precisely
when $\ell<j$. A set in $\mathcal H$ with $\ell$ full pairs misses
$\ell-1$ pairs. The second rule sends it to $\mathcal L$ with
$\ell-1$ full pairs if $i^*\in S$ and $\ell$ otherwise. In the former
case the image lies below the boundary, and in the latter it contains
$i^*$. Thus the second rule applies in both directions and is its own
inverse. The first rule keeps the singleton $i$ on its pair and
complements all other pairs. This preserves the boundary condition and
is also its own inverse.

Since $S\cap F_i(S)=\{i\}$ and $|S|\ge2$, there are no loops or
ambiguities of edge colour. The edges of colour $i$ form a matching
covering exactly the sets containing $i$, and every edge between two
such sets has colour $i$. The matching is therefore induced.
Permutations of the pairs and swaps within pairs act transitively on
colours and preserve the rule, so the matchings have equal size $r$.
Each vertex has degree $|S|$. For $N=|\mathcal L|+|\mathcal H|$ this gives
\begin{equation}\label{eq:paired-surplus}
  r-N/4=\frac{|\mathcal H|}{4b}.
\end{equation}

Let $L_\ell,H_\ell$ count the sets in the two layers with exactly
$\ell$ full pairs. Choosing full and empty pairs and then one colour
on each remaining pair gives
\[
 L_\ell=\frac{b!\,2^{b-2\ell}}{\ell!^2(b-2\ell)!},\qquad
 H_\ell=\frac{2\ell}{b-2\ell+1}L_\ell .
\]
In particular, with $A_\ell=L_\ell+H_\ell$,
\[
 A_\ell=\binom{b+1}{2\ell}\binom{2\ell}{\ell}2^{b-2\ell},
 \qquad H_\ell/A_\ell=2\ell/(b+1).
\]
Fix $0<\alpha<1/4$ and put $j=\lfloor\alpha b\rfloor$. For
$1\le\ell\le j$ we have
\[
 \frac{A_{\ell-1}}{A_\ell}
 =\frac{4\ell^2}{(b-2\ell+3)(b-2\ell+2)}
 \le\left(\frac{2\alpha}{1-2\alpha}\right)^2<1 .
\]
Hence $N=\Theta(A_j)$ and
$\sum_{\ell=0}^j(j-\ell)A_\ell=O(N)$ by a geometric series. It follows
that $|\mathcal H|/N=2\alpha+O(1/b)$. Stirling's formula gives
\[
 \log N=b\bigl(1+h_2(2\alpha)\bigr)+O(\log b).
\]
Consequently $t/\log N\to 2/(1+h_2(2\alpha))$ and
\eqref{eq:paired-surplus} gives $r-N/4=\Theta(N/\log N)$.
As $2\alpha$ varies over $(0,1/2)$, binary entropy increases continuously
from $0$ to $1$, giving every required $c\in(1,2)$.
Passing to the bipartite double cover doubles $N$ and $r$ while
preserving $t$, so the same limits and order of surplus hold there.
\end{proof}

\subsection{How large can the surplus be?}\label{sec:surplus}
For $1<c<2$, define $A(c)$ as the supremum of
$\limsup (r-N/4)\log N/N$ over all sequences with $N\to\infty$,
$r\ge N/4$ and $t/\log N\to c$. Write $A_{\rm bip}(c)$ for the same
quantity with bipartiteness required. The results above give
\begin{equation}\label{eq:frontier}
 \frac{h_2^{-1}(2/c-1)}{2c}\le A_{\rm bip}(c)\le A(c)
                 \le\frac{2-c}{4c^2},
\end{equation}
where the inverse is taken on $[0,1/2]$. Indeed the construction has
limiting surplus coefficient $\alpha/c$. The outer bounds differ for
every interior $c$ since $h_2(x)>2x$ for $0<x<1/2$. A different
construction attains the upper bound.

\begin{theorem}[Sharp surplus]\label{thm:sharp}
For every $1<c<2$,
\[
             A_{\rm bip}(c)=A(c)=\frac{2-c}{4c^2}.
\]
The value is attained as a limit, not just a limsup. In particular
$A(3/2)=1/18$, whereas the paired construction alone gives
$h_2^{-1}(1/3)/3=0.0204968\ldots$.
\end{theorem}
The upper bound is \eqref{eq:super-quarter}. The next two subsections
prove the matching lower bound. The fixed-$c$ limit does not give
a construction with a bounded additive gap at $c=2$.

\paragraph{An obstruction to a product construction.}
If $G$ is the Cartesian product of two finite graphs $G_1,G_2$ each
with at least one edge, no partition of its edges into $t$ induced
matchings can have $\bar r>N/4$. Indeed the support of each colour
meets any four-cycle in at most two vertices. Three such vertices
would force two adjacent edges to have that colour. The degree sum
around each four-cycle is therefore at most $2t$. Apply this to the
rectangle from independent uniform edges $x_1y_1,x_2y_2$ in the two
factors. Summing over its corners and dividing by two gives
$\sum_{i=1}^2(d_i(x_i)+d_i(y_i))\le t$, where $d_i$ denotes degree
in $G_i$. If $m_i,V_i$ are the factor degree means and variances,
expectation yields
\[
  2(m_1+m_2)+2V_1/m_1+2V_2/m_2\le t.
\]
The product has mean degree $m_1+m_2$, proving the claim. This
argument allows any assignment of colours to the product edges.

\subsection{Turning a finite block into a graph}\label{sec:block}

We prove the lower bound in Theorem~\ref{thm:sharp}. The construction
will have only edges with $h_e=1$ or $2$, the two equality cases of
the integer bound in \eqref{eq:interp-charge} for $u=1$.
There are two issues. Simply multiplying independent blocks gives
zero surplus. We will change the multiplicities according to the
\emph{total} degree. For this to work, the matching problem inside
one block must have room to change both of its marginals.

Fix $2b$ colours. A block consists of a family $\mathcal S$ of subsets
of these colours with positive integer weights $w(S)$. Write
\[
 D=\sum_{S\in\mathcal S}w(S),\qquad x(S)=|S|-b,\qquad
 v=\frac1D\sum_{S\in\mathcal S}w(S)x(S)^2 .
\]
We impose the following conditions.
\begin{itemize}
\item The family and weights are invariant under complementation and
under a group transitive on the colours. The values of $x$ include
$0$ and $1$.
\item For each colour $i$, put $\mathcal S_i=\{S\in\mathcal S:i\in S\}$.
There is a nonnegative matrix on two copies of $\mathcal S_i$, with
row and column sums $w$, whose positive entries form a connected
bipartite graph. Every positive entry $(S,T)$ satisfies
\[
                S\cap T=\{i\},\qquad |S|+|T|\ge 2b .
\]
\end{itemize}
Connectivity here is required of the \emph{positive entries of the
matrix}, not just of the graph of allowed entries.

\begin{lemma}[Reweighting a block]\label{lem:reweight}
For any fixed block $\mathcal B$ as above there are bipartite $(r,t)$-graphs with
\[
  t=2bn,\qquad \log N=n\log D+O_{\mathcal B}(\log n),\qquad
  \mu=\frac{2tr}{N}-\frac t2\longrightarrow\frac{v}{b}
  \quad(n\to\infty).
\]
The implicit constant may depend on the fixed weights.
\end{lemma}

\begin{proof}
For any $i$ put
\[
 p_j=\sum_{\substack{S\in\mathcal S_i\\x(S)=j}} w(S).
\]
By transitivity this does not depend on $i$. Complementation gives
$\sum p_j=D/2$. Summing over $i$ and using $\sum_S w(S)x(S)=0$ gives
\[
          \frac{\sum_j j p_j}{\sum_j p_j}
          =\frac{\sum_S |S|\,x(S)w(S)}{bD}=\frac vb .
\]
Our aim is to make the total degree offset have this mean.

\paragraph{Integer multiplicities.}
Choose $K=8bD$, $\rho=K/(K+1)$ and
$R=\lceil 4\log_{1/\rho} n\rceil$ for $n\ge2$. Set
\[
 \psi(z)=(K+1)^R\rho^{\min(|z|,R)},\qquad
 \Phi(z)=\sum_j p_j\psi(z-j)\qquad(z\in\mathbb Z).
\]
The even function $\psi$ has positive integer values, and the ratio
between consecutive values in either direction is at most $1+1/K$.
Take $n$ disjoint copies of the palette. On \emph{each} shore take
\[
       \Phi\Big(\sum_{\ell=1}^n x(S_\ell)\Big)
                         \prod_{\ell=1}^n w(S_\ell)
\]
vertices of label $(S_1,\ldots,S_n)\in\mathcal S^n$.
Here labels on \emph{both} shores prescribe incident colours, without
complementing the right label.

\paragraph{Matching the copies.}
Fix a colour $i$ in one block. For every fixed tuple outside this
block on the left, prescribe the complementary tuple on the right.
These choices partition both sides of the matching problem. If the
outside offset on the left is $z$, the right offset is $-z$. After
removing a common outside weight factor, the two lists of counts are
\[
       w(S)\Phi(z+x(S)),\qquad w(T)\Phi(-z+x(T))
                  \qquad(S,T\in\mathcal S_i).
\]
Their totals agree: $\sum_{u,j}p_u p_j\psi(z+u-j)$ is even in $z$,
by interchanging $u,j$. This is the reason for the convolution in
the definition of $\Phi$.

For a nonempty proper set $I$ of rows let $\Gamma(I)$ denote its
neighbours in the positive support of the block matrix. With
$w(I)=\sum_{S\in I}w(S)$, we have
\[
                     w(\Gamma(I))\ge w(I)+1 .
\]
Indeed the matrix gives the weak inequality. Equality would forbid
all entries from the other rows into $\Gamma(I)$, contradicting
connectivity. The improvement by one uses integrality of the
\emph{marginals} only. By evenness of $\psi$, all the values of $\psi$
in the two lists are evaluated within $2b$ of $z$, after reflection
if necessary. Thus the largest multiplier $\Phi$ divided by the
smallest is at most
\[
       (1+1/K)^{4b}\le \exp(1/(2D))\le 1+1/D .
\]
Indeed, if $m_-,m_+$ are the least and greatest multipliers, the
rows in $I$ now require at most $m_+ w(I)\le m_-(w(I)+1)$ copies,
which their neighbours supply. The full set of rows has equality
by the convolution identity. Replace each label by its prescribed
copies and each positive matrix entry by all edges between the two
classes of copies. It suffices to check
Hall's condition on unions of entire row classes, since completing
a partial class does not enlarge the neighbourhood. Equal totals
then give a perfect matching on the copies. This complete expansion
is only an auxiliary graph: retain just the chosen matching edges.

Do this independently for each colour. Each joined pair shares
exactly the intended colour, so there are no parallel edges and each
matching is induced. Every prescribed incidence is used. All colour
classes have the same size by symmetry of the counts under block
permutations and the transitive action within each block. The
matchings themselves need not be chosen equivariantly.

\paragraph{Size and mean.}
Let $Z$ be the sum of $n$ independent offsets sampled with probabilities
$w(S)/D$. Then $N=2D^n\mathbb E\Phi(Z)$, so the asserted size estimate
follows from $1\le\Phi(z)\le (D/2)(K+1)^R$. The actual mean offset is
$\mathbb E[Z\Phi(Z)]/\mathbb E\Phi(Z)$.

For each fixed integer $z$, $\sqrt n\,\Pr(Z=z)$ tends to
$(2\pi v)^{-1/2}$ and is bounded uniformly in $n,z$. To recall the
argument, the characteristic function of one offset is
$1-vu^2/2+O_{\mathcal B}(|u|^3)$ near zero, and has modulus strictly less than
one elsewhere on $[-\pi,\pi]$ because the support contains $0,1$.
In the Fourier inversion integral its $n$th power is bounded in
modulus by $\exp(-c_{\mathcal B} n u^2)$ for some $c_{\mathcal B}>0$.
Rescale by $\sqrt n$ and apply dominated convergence.

Replacing $\Phi(z)/(K+1)^R$ by $\phi(z)=\sum_j p_j\rho^{|z-j|}$
costs at most $(D/2)n^{-4}$ uniformly. This is negligible in both
expectations even after multiplication by $\sqrt n$, as $|Z|\le bn$.
Since $\sum_z(1+|z|)\phi(z)<\infty$, the local estimate and dominated
convergence give
\[
      \mu\longrightarrow
      \frac{\sum_z z\phi(z)}{\sum_z\phi(z)}
      =\frac{\sum_j j p_j}{\sum_j p_j}=\frac vb .
\]
The middle equality uses symmetry of $\rho^{|z|}$.
\end{proof}

\subsection{Blocks of nearly optimal size}\label{sec:mix}

Partition the $2b$ colours into $b$ numbered pairs. We need two
families on disjoint sets of pairs. Each will have connected matrices
as in Lemma~\ref{lem:reweight}.

\paragraph{Free pairs.}
On $a$ pairs take all subsets $S$, with weights
\[
                w_{\rm f}(S)=1+|S|(2a-|S|).
\]
This is the sum of the uniform weight one and, for each unordered
pair of \emph{colours}, weight one on the sets choosing exactly one
of them. In the uniform part use the bijection $S\mapsto S^c\cup\{i\}$
on sets containing $i$. In a part with one imposed pair use the
same map unless $i$ is in that pair, in which case delete its mate
from the image. These are involutions between the two copies.
Adding the matrices gives the prescribed margins. The support is
connected: for every $j\notin S$ there is a two-edge path from
$S$ to $S\cup\{j\}$ on the left, via $(S^c\setminus\{j\})\cup\{i\}$
on the right, using the imposed pair $\{i,j\}$ and then the uniform
part. The total weight and variance of the size are
\[
 D_{\rm f}=2^{2a}\left(1+\tfrac12\binom{2a}{2}\right),\qquad
 v_{\rm f}=\frac a2-\frac12\frac{\binom{2a}{2}}{2+\binom{2a}{2}} .
\]
Indeed each imposed pair reduces the variance by $1/2$ without
changing the mean.

\paragraph{Paired part.}
On $k\ge4$ pairs use weight one on the sets with at most one full
pair and at most one empty pair, allowing both simultaneously. Thus
\[
 D_{\rm p}=2^k\left(1+k+\frac{k(k-1)}4\right),\qquad
 v_{\rm p}=\frac{k}{1+k+k(k-1)/4}.
\]
We give the matrix explicitly. Among sets containing $i$, write
$O,P,Q,R$ for those with a singleton on the pair of $i$ and respectively
no exception, a full pair, an empty pair, or both, elsewhere. Write
$U,V$ for those full on the pair of $i$, with respectively no exception
or one empty pair elsewhere. In units of $2^{k-1}$ the six sizes are
\[
    (1,z,z,y,1,z),\qquad z=(k-1)/2,\qquad y=(k-1)(k-2)/4 .
\]
In the same units prescribe the following total masses from one
type to another, symmetrically in the two types:
\[
\begin{array}{c|cccccccc}
 \text{types}&OO&OU&OV&UQ&QP&PV&VR&RR\\ \hline
 \text{mass}&1/8&3/4&1/8&1/4&z-1/4&1/4&z-3/8&y-z+3/8 .
\end{array}
\]
Each off-diagonal entry gives the indicated mass in \emph{each}
direction; count a diagonal entry just once.
Distribute each mass uniformly on the ordered pairs of those types
whose intersection is exactly $\{i\}$. All listed pairs have total
size $2k$ or $2k+1$. To see they occur, start with $S^c\cup\{i\}$.
For $OU,PV$ make no deletion; for $OO,QP,RR$ delete the mate of $i$;
for $OV,UQ,VR$ delete a colour on another singleton pair of $S$.
The stabilizer of $i$ acts transitively within each type, so the
displayed row totals, which sum over target types to the six sizes,
give unit margins at every label. All displayed masses are positive.

The $O$ labels on the left are connected: a path of types
$O,U,Q,U,O$ can flip any one of the other singleton choices. Namely,
make that pair empty at $Q$ and use the two different choices at
the two $U$ labels. The $OO$ edges reach all $O$ labels on the right.
Every other label has a path to type $O$, by the positive type
masses and transitivity. This proves connectivity.

\paragraph{Mixing the two parts.}
Let $a\ge2$, $k=b-a\ge4$. In the cyclic order of the $b$ pairs
choose an interval of $a-1$ pairs and add any one pair outside it.
Call their union $F$. Use the free family on $F$ and the paired
family on its complement, multiplying the two weights. Now
\emph{sum} the product weights over all $b(k+1)$ choices, counting
different choices even when they give the same $F$. The resulting
weights on the union of labels are invariant under rotation, swaps
within pairs and complementation. The rotations and swaps act
transitively on colours. A transversal and a transversal with one
extra colour give offsets $0$ and $1$. Since both parts have their sizes
centred at half their respective palette sizes, we obtain
\[
        D=b(k+1)D_{\rm f}D_{\rm p},\qquad
        v=v_{\rm f}+v_{\rm p},\qquad
        \log D=b+a+O(\log b),\quad v=a/2+O(1).
\]

For a fixed $i$ and a fixed choice of $F$, use the matrix in the
part containing $i$ and complement the entire label of the other
part, multiplying the matrix by that other weight. Sum these
matrices on the union of the labels. The margins and intersection
condition are immediate. To see why the support is connected,
observe that, on the left, we can change the part containing $i$
arbitrarily among its allowed labels containing $i$, keeping the
other part fixed. We may also change the choice of $F$ whenever the
current label belongs to both families.

Let $h$ be the pair of $i$. If $h\notin F$, first make the paired
part all singletons. Replace the extra pair of $F$ by $h$. This
is allowed because the pair leaving $F$ creates at most one
exception in the paired part. Now $h\in F$. Fix a target transversal
(one colour per pair) containing $i$. Set every pair of $F$ to its
target singleton. We can switch to \emph{any} other admissible $F'$
containing $h$: the pairs leaving the free part are singletons, so
the number of exceptions cannot increase. For each pair there is
such an $F'$ containing it and $h$, by starting the interval at $h$
and using the extra pair if needed. Repeated changes thus reach
the same target transversal from every left label. Each right
label has a neighbour, proving connectivity. The switching uses
overlaps of labels, not a Cartesian product of graphs.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:sharp}]
Fix $1<c<2$ and choose $b\to\infty$ with $a/b\to 2/c-1$.
For each fixed block take $n$ large enough in
Lemma~\ref{lem:reweight} that $t/\log N$ and $\mu$ are within
$1/b$ of $2b/\log D$ and $v/b$, respectively, and $N$ increases.
No estimate uniform in $b$ is needed. Along this diagonal,
\[
 \frac{t}{\log N}\to c,\qquad \mu\to\frac{2/c-1}{2},\qquad
 \frac{(r-N/4)\log N}{N}
     =\frac{\mu\log N}{2t}\to\frac{2-c}{4c^2}.
\]
The limiting $\mu$ is positive, so a finite initial segment can be
discarded. The graphs are bipartite and the upper bound was proved
for arbitrary graphs. This proves the theorem.
\end{proof}

\section{The exact bipartite bound and the variance term}\label{sec:quarter}

We first prove a preliminary bound with a useful estimate of the
entropy losses. Theorem~\ref{thm:lattice} below raises the two
uniform coefficients to $9/8$ and $1$, respectively.

\begin{theorem}\label{thm:main}
Suppose a simple graph on $N$ vertices decomposes into $t$ induced
matchings of $N/4$ edges each, where $4\mid N$. Let $V$ denote its
degree variance. Then
\begin{align}
 t+\tfrac34 V &\le 2\log(2N),\label{eq:gen}\\
 t+\tfrac14 V &\le 2\log N \qquad\text{if the graph is bipartite}.
 \label{eq:bip}
\end{align}
If a bipartite graph attains $t=2\log N$, it is a cube with the standard
colouring up to isomorphism and permutation of the colours.
For $t\ge40$, in each of \eqref{eq:gen} and \eqref{eq:bip} the coefficient can be replaced by
$13/8-40/t$, even when only the average matching size is $N/4$.
\end{theorem}

We give details of the changes to the method of \cite[Sections 2--3]{JX}.
The first two reveals require special care when the two shores have
different sizes. For the other reveals a backward recursion allocates
the entropy losses without using a continuous approximation for small $t$.

\subsection{The two charging rules}
Use the notation $B,M,L,b_i,Y,W,\mathcal F_k,p,q_i,z_i$ from
Section~\ref{sec:interp}. For \eqref{eq:gen} use the double cover even
when the original graph is bipartite. For \eqref{eq:bip} use the
original graph directly. Here $m=t/2$, so $\mathbb E[YW]=0$ and
$\mathbb E[W^2]=V$. Write $y_k=\mathbb E[Y\mid\mathcal F_k]$,
$s_k=t-k$ and let $m_k$ be the number of vertices with the observed
prefix. Set $R=\mathbb E\log m_t$ and $\Delta=t/2-L$.
We use \cite[Lemma 3.1]{JX}, retaining the slightly better
constant from its proof. Put $C_1=72/5$ and $C_2=65/2$.
For $D(p,q)=h_2(q)/4-\min\{pq,(1-p)(1-q)\}$ and $U$ equal to minus
the logarithm of the probability of the observed outcome of a Bernoulli
bit with mean $q$,
\begin{equation}\label{eq:scalar}
 D(p,q)\ge (2p-1)^2 h_2(q)/C_1,\qquad
 \mathbb E(U-11/10)_+\le45D(p,q).
\end{equation}
Indeed, for $x=|1-2q|$, \cite[eq.~(3.2)]{JX} and
$1-1/(2\ln 2)>5/18$ give
\[
 D(p,q)\ge\beta(q):=h_2(q)/4-q(1-q)\ge x^2 h_2(q)/C_1 .
\]
The first bound in \eqref{eq:scalar} follows by checking $p=0,1-q,1$
and using concavity of the difference on each intervening interval.
The second is the bound of \cite{JX} with $\beta(q)\le D(p,q)$.

For $t\ge4$ define the expected number of early steps by
\[
 T/t=\begin{cases}
 39/100 & (4\le t\le8),\\
 79/200 & (9\le t\le11),\\
 2/5 & (12\le t\le25),\\
 13/32 & (t\ge26).
 \end{cases}
 \qquad a=T/(2t),\qquad
 \theta_k=\min\{1,(T-k)_+\}.
\]
Round $T$ to its two neighbouring integers with probabilities preserving
its mean, independently of the vertex and order. Use the early rule
for that many initial steps. At step $k+1$ the next coordinate is $I$.
Write $A_k=\mathbb E D(p,q_I)$. Put
\[
 S=R/4+\sum_{k<t}\theta_k A_k,\qquad
 Z=-\tfrac12\sum_{k<T}\frac{\theta_k}{s_k}\mathbb E[y_k W].
\]
All sums indexed by reveal times start at zero unless otherwise stated.

\begin{lemma}\label{lem:charging}
For either the double cover or the original bipartite graph,
\begin{equation}\label{eq:core}
 \Delta/4+aV+S\le Z .
\end{equation}
\end{lemma}
\begin{proof}
An edge is successful when the first coordinate that distinguishes
its endpoints is its own colour. An early success earns one unit.
The bound at a split used in Section~\ref{sec:interp} is then
$h_2(q_I)/4-D(p,q_I)+z_I$ per vertex. Averaging $z_I$ gives
$-\mathbb E[y_k W]/(2s_k)$.

For clarity we recall why the late rule of \cite{JX} works on the
original bipartition. At a node, for an index $i$ with $0<q_i<1$, set
$q=q_i$, $l_1=-\log(q)/4$, $l_0=-\log(1-q)/4$ and
$l(u)=u l_1+(1-u)l_0$. This tangent majorizes $h_2(u)/4\ge u(1-u)$.
Within a layer $W=w$ let $p_w,q_w,z_{i,w}$ denote the corresponding
conditional values. Clip $1-q_w$ to the interval
\[
 [\min(1/2,l_1),\ \max(1/2,1-l_0)]
\]
and call the result $\lambda_w$. The interval has length at most
$1/2$ because $l_1+l_0\ge1/2$ and both are nonnegative.
Each of $\lambda_w q_w$ and $(1-\lambda_w)(1-q_w)$ is at most $l(q_w)$.
Before clipping both products are $q_w(1-q_w)$, and any increase is
bounded by the corresponding summand of $l(q_w)$.

Charge a late success $uv$, from left to right, the amount
$\lambda_{W(u)}+1-\lambda_{W(v)}$. This is at least $1/2$ and equals
one if $h_e=2$, since then $W(u)=W(v)$. Counting the two types of
endpoints separately gives an upper bound per vertex of the layer
\[
 p_w\lambda_w q_w+(1-p_w)(1-\lambda_w)(1-q_w)+z_{i,w}
 \le l(q_w)+z_{i,w}.
\]
Averaging the affine term over layers gives $h_2(q_i)/4$.
Within each layer the remaining bits have fixed sum, so their
covariances with $Y$ sum to zero. Constant bits give zero charge and
zero covariance. Averaging over $I$ thus gives the late bound
$\mathbb E[h_2(q_I)\mid\mathcal F_k]/4$. Summing with the early
bound and using $\sum_k\mathbb E h_2(q_I)=L-R$ gives an upper bound
$L/4-S+Z$ for expected total charge per vertex.

For an edge with $h$ differing coordinates, the probability of late
separation is $P_h=\mathbb E\binom K h/\binom t h$, with $K$ the number
of late steps. Conditional on the timing, the first separating index is
uniform among the $h$ indices. Consequently the expected charge is
at least $(1-P_h/2)/h$, and equals $1/2$ for $h=2$.
We claim that it is at least $1/2+a(2-h)$ for every $h$.
At $h=1$ this follows from $P_1=1-T/t$. At $h=3$ we need
$P_3\le 3T/t-1$. For $t\ge26$ the linear interpolation of
$\binom K3$ on the integers is convex. Replacing $K$ by a binomial
variable of the same mean increases its expectation by Jensen's
inequality, giving $P_3\le(19/32)^3<7/32$. For $4\le t\le25$,
writing $k=\lfloor t-T\rfloor$, the exact check is
\[
 P_3=\frac{k(k-1)(k-2+3(t-T-k))}{t(t-1)(t-2)}
 \le 3T/t-1.
\]
The finite verification is given below. For $h\ge4$ use $1/(2h)$
at $h=4$ and nonnegativity thereafter. Summing the affine bound gives
$t/8+aV$ since $M^{-1}\sum_e(2-h_e)=V$. Comparison proves
\eqref{eq:core}.
\end{proof}

\subsection{The first two reveals on unequal shores}

For the direct bipartite proof write $\eta=\mathbb E Y$, so that the
left shore has proportion $(1+\eta)/2$. At present assume each
matching has exactly $N/4$ edges. Every colour then occurs at $N/4$
vertices on each shore. The mean of each bit is $(1-\eta)/2$ and
\[
 \mathbb E W=-t\eta/2,\qquad t^2\eta^2/4\le V .
\]
The contribution from $k=0$ to $Z$ is $\eta^2/4\le V/t^2$.
If the first index is $i$, conditioning on the observed bit gives
\[
 y_1=\begin{cases}
 \eta/(1-\eta)& b_i=1,\\
 \eta/(1+\eta)& b_i=0.
 \end{cases}
\]
The denominators are positive since each shore has at least $N/4$
vertices. Average over $i$ at a fixed vertex, using
$\sum_i(2b_i-1)=2W$, and then over vertices. We obtain
\[
 -\mathbb E[y_1W]=\frac{\eta^2}{1-\eta^2}
 \left(\frac t2-\frac{2V}{t}\right)
 \le\frac{t\eta^2}{2}.
\]
Thus the first two terms together contribute at most
$b_0V$, where $b_0=t^{-2}+1/(t(t-1))$.

For the double cover each bit is fair on each shore. The joint law of
any two fair bits is invariant under simultaneous complementation.
As the two shores use complementary strings on corresponding vertices,
$y_0=y_1=y_2=0$ in this case. The estimates below therefore start at
$j_0=3$ with $b_0=0$ for the cover, and at $j_0=2$ with the cost just
computed for a direct bipartition. For large $t$ we will start at
$j_0=0$ with $b_0=0$, avoiding any constraint on individual sizes.

\subsection{A discrete allocation of the prefix losses}

\paragraph{Cumulative information.}
Rather than paying for individual bit costs above a fixed threshold,
we bound the excess over the entire prefix. Define
\[
 f(z)=
 \begin{cases}
 0& z\le0,\\
 z^2 &0\le z\le1/2,\\
 z-1/4 &z\ge1/2 .
 \end{cases}
\]
This function majorizes $(z-1/4)_+$. Its derivative is between zero
and one and is $2$-Lipschitz. For a bit of mean $q$ put $X=U-1$,
with $U$ as in \eqref{eq:scalar}. For any fixed $z$ we claim
\begin{equation}\label{eq:smooth}
 \mathbb E[f(z+X)-f(z)]\le C_2 D(p,q).
\end{equation}
Since $\mathbb E X\le0$, the left side is at most each of
$\mathbb E X_+$ and $\mathbb E X^2$. Write $x=|1-2q|$ and
$B=C_2/C_1=325/144$. It suffices to bound one of these expectations
by $B x^2 h_2(q)$.

If $x\ge67/100$, then $Bx^2\ge1$ and $\mathbb E X_+\le h_2(q)$.
For $3/10\le x\le67/100$, we have $x(1-x^2)\ge273/1000$ and
$h_2(q)\ge1-x^2$. Using $-(1-x)\ln(1-x)\le x-x^2/2$
and $\ln2>9/13$, we get
\[
 \mathbb E X_+=\frac{-(1-x)\ln(1-x)}{2\ln2}
 \le\frac{221}{360}x
 <B\,\frac{273}{1000}x\le Bx^2 h_2(q).
\]
Finally suppose $x\le3/10$. The inequality
$u(\ln u)^2\le (u-1)^2$ for $u>0$ follows from
$2|\sinh(v/2)|\ge|v|$ with $v=\ln u$. Applying it at $1+x,1-x$
gives
\[
 \mathbb E X^2=
 \frac{(1+x)\ln^2(1+x)+(1-x)\ln^2(1-x)}{2(\ln2)^2}
 \le\frac{x^2}{(\ln2)^2}\le\frac{169}{81}x^2 .
\]
Since $4\beta(q)=h_2(q)-1+x^2\ge(5/18)x^2 h_2(q)$, we have
$h_2(q)\ge(1-x^2)(1+5x^2/18)$. This lower bound decreases in $x$,
and at $3/10$ its product with $B$ exceeds $169/81$.
This proves \eqref{eq:smooth}.

Apply \eqref{eq:smooth} conditionally with $z=L-\log m_i-i$,
conditioning also on the next coordinate. The next value of $z$
is $z+X$, so telescoping from $f(0)=0$ gives
\[
 \mathbb E(L-\log m_k-k-1/4)_+\le C_2\sum_{i<k} A_i .
\]
Put $d_k=t/2-k-1/4>0$ for $0\le k<T$. We obtain
\begin{equation}\label{eq:prefix}
 d_k\mathbb E y_k^2\le C_1s_k A_k+R+C_2\sum_{i<k}A_i+\Delta_+,
 \qquad \Delta_+=\max(0,\Delta).
\end{equation}
Indeed the entropy of the remaining string in a prefix class equals
$\log m_k-\mathbb E[\log m_t\mid\mathcal F_k]$ and is at most the sum
of the remaining bit entropies. Multiply by $y_k^2$ and use
\eqref{eq:scalar} to obtain
$\mathbb E[y_k^2\log m_k]\le C_1s_k A_k+R$.
In the other direction multiply
\[
 \log m_k\ge d_k-\Delta-(L-\log m_k-k-1/4)_+
\]
by $y_k^2\le1$ and apply the cumulative bound.

\paragraph{Weights.}
Take weights $w_k>0$ on $J=\{k:j_0\le k<T\}$, zero elsewhere, satisfying
\begin{equation}\label{eq:alloc}
 C_1s_i w_i+C_2\sum_{k>i}w_k\le\theta_i\quad(0\le i<t),
 \qquad \sum_k w_k\le1/4 .
\end{equation}
Write $B_* = \sum_{k\in J}\theta_k^2/(s_k^2 w_k d_k)$ with the empty sum
equal to zero. Adding \eqref{eq:prefix} with these weights yields
\[
 \sum_{k\in J} w_k d_k\mathbb E y_k^2\le S+\Delta_+/4 .
\]
Applying Cauchy--Schwarz twice gives
\[
 Z\le b_0 V+\tfrac12\sqrt{VB_*(S+\Delta_+/4)}
   \le (b_0+B_*/16)V+S+\Delta_+/4 .
\]
Consequently
\begin{equation}\label{eq:finalcoef}
 \Delta/4+\tfrac18\kappa V\le\Delta_+/4,\qquad
 \kappa=8(a-b_0-B_*/16).
\end{equation}
Whenever $\kappa>0$, this implies $t+\kappa V\le2L$.
For $\Delta<0$ this follows by multiplication by eight. Otherwise
$V=0$ and $Z=0$, and \eqref{eq:core} forces $\Delta=0$.

\paragraph{Small parameters.}
For $4\le t\le45$ take the direct or cover starting index as above.
In decreasing order of $k\in J$ choose
\[
 w_k=\frac{\theta_k-C_2\sum_{i>k} w_i}{C_1s_k}.
\]
For the last index the numerator is positive. At each index,
$C_2\sum_{i\ge k}w_i$ is a convex combination of
$C_2\sum_{i>k}w_i$ and $\theta_k$ with weight $C_2/(C_1s_k)<1$ on $\theta_k$.
Thus the tail remains strictly below one, proving positivity and
\eqref{eq:alloc}, including the indices before $j_0$.

The table gives the floor of the minimum of $1000\kappa$ on each
integer interval, using the indicated start.
\[
\begin{array}{c|rrrrrrrr}
 t &4\text{--}7&8\text{--}11&12\text{--}15&16\text{--}19&
 20\text{--}25&26\text{--}31&32\text{--}39&40\text{--}45\\ \hline
 j_0=2&255&259&365&504&671&797&928&1042\\
 j_0=3&1560&846&752&753&826&892&990&1082
\end{array}
\]
Here is sufficient pseudocode to reproduce the finite checks. All
divisions are rational. The accompanying script also checks each
coefficient inequality in \eqref{eq:alloc}.
\begin{verbatim}
C1 = 72/5; C2 = 65/2
for t = 4,...,45:
    T = t * early_fraction(t)  # as in Section 3.1
    if t <= 25:
        k = floor(t-T)
        assert k*(k-1)*(k-2+3*(t-T-k)) <= (3*T/t-1)*t*(t-1)*(t-2)
    for j0 in [2,3]:
        b0 = 1/t^2+1/(t*(t-1)) if j0 == 2 else 0
        tail = B = 0
        for k = ceil(T)-1 down to j0:
            q = min(1,T-k)
            w = (q-C2*tail)/(C1*(t-k))
            tail = tail+w
            B = B+q^2/((t-k)^2*w*(t/2-k-1/4))
        record 8*(T/(2*t)-b0-B/16)
\end{verbatim}

\paragraph{Large parameters.}
For $t\ge40$ use $j_0=0$ and set $z=19t/32$,
$g(x)=z^3/(t-x)^3$ on $[0,T]$. Take
$w_k=\theta_k g(k)/(C_1s_k)=\theta_k g'(k)/(3C_1)$.
The intervals $[k,k+\theta_k]$ partition $[0,T]$ and $g'$ increases.
Since $C_2\le3C_1$, we have $C_2\sum_k w_k\le1-g(0)$ and, when
$i$ has positive weights after it, $C_2\sum_{k>i}w_k\le1-g(i)$
and $\theta_i=1$.
At the final index $g(i)\le1$ suffices. This proves \eqref{eq:alloc}.
Here $d_k\ge(1-1/(2t))(t/2-11k/10)$ and $C_1/(1-1/(2t))\le15$.
Since $(1-x)^2/(1/2-11x/10)$ increases on $[0,13/32]$, an integral
bounds the left Riemann sum.
\begin{align*}
 t B_* &\le \frac{15}{(19/32)^3}
      \int_0^{13/32}\frac{(1-x)^2}{1/2-11x/10}\,dx\\
 &=\frac{4800}{209^3}
   \left(\frac{160^2-17^2}{2}+384(160-17)+192^2\ln(160/17)\right)
 <80 .
\end{align*}
The last step follows from $\sum_{i=0}^8(9/4)^i/i!>160/17$.
Thus $\kappa>13/8-40/t\ge5/8$, and this exceeds $3/4$ for $t\ge46$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Equation~\eqref{eq:finalcoef} proves both inequalities for $t\ge4$.
For $1\le t\le3$ the degree-sum bound gives $V\le t/4$ and $N\ge4$,
which suffice. The case $t=0$ is immediate. At equality in the
unpenalized bipartite bound, $V=0$, $d=t/2=\log N$ is an integer,
and $d\ge2$. The cube assertion follows from
Theorem~\ref{thm:regular-gap} below.
\end{proof}

\paragraph{A barrier for the best variance coefficient.}
Let $\kappa_*$ be the largest universal coefficient of $V$ in
\eqref{eq:gen}. Consider the $3$- and $6$-subsets of $[8]$, joining
each $3$-set $S$ by colour $i\in S$ to $S^c\cup\{i\}$. The inverse
at any $6$-set $T$ containing $i$ is $T^c\cup\{i\}$. Each edge has
a singleton intersection, so every colour induces a matching.
There are $56+28=84$ vertices, $21$ edges per colour, and the degree
variance is $2$. This yields
\[
 \tfrac34\le \kappa_*\le (2\log(168)-8)/2=\log(10.5).
\]
For the bipartite inequality this example gives $\log(5.25)$ as an
upper bound. The star $K_{1,3}$ improves the latter to $4/3$.

\subsection{Larger matchings and an asymptotic coefficient}
\label{sec:larger}

One can retain a linear penalty in the surplus without passing to a
random subgraph. The parameter $\mu=2t(\bar r-N/4)/N$ from
Section~\ref{sec:interp} measures this surplus in units of degree.
Use $M=2N$ in general and $M=N$ for bipartite graphs.

\begin{theorem}\label{thm:asymptotic}
Suppose $\bar r\ge N/4$ and $t\ge40$. Then
\begin{equation}\label{eq:surplus-large}
 t+(13/8-40/t)V+(13t/16-1)\mu\le2\log M.
\end{equation}
For all sufficiently large $t$ we also have
\begin{equation}\label{eq:tau}
 t+\left(2-\frac{60(4+H_t)}{t}\right)V+(t-2)\mu\le2\log M.
\end{equation}
In particular every fixed variance coefficient less than $2$ is
admissible at the threshold for all sufficiently large $t$. The
individual matchings need not have equal sizes.
\end{theorem}

\begin{proof}
We first keep the parameters in the large-$t$ case of
Section~\ref{sec:quarter}, so $j_0=0$. The lower bound on expected charge
per vertex becomes $m/4+a(V+m\mu)$ by the edge sum preceding
\eqref{eq:interp-charge}. For an early step, $2s_k\mathbb E z_I$
is now
\[
 \mu(1-\mathbb E y_k^2)-\mathbb E[y_kY(d-m)]
 \le\mu+\sqrt{V\mathbb E y_k^2}.
\]
The late rule is unchanged because it uses only the constancy of the
bit sum on a layer and the equality $W(v)=W(w)$ when $h_{vw}=2$.
The prefix estimate \eqref{eq:prefix} uses no degree assumption.
Writing $H_\theta=\sum_k\theta_k/s_k$, the same weighted
Cauchy--Schwarz estimate therefore gives
\[
 \Delta/4+(a-B_*/16)V+
 \bigl(1/4+am-H_\theta/2\bigr)\mu\le\Delta_+/4 .
\]
Here $m\ge t/2$ and $H_\theta\le T/(t-T)=13/19$, so
$2+8am-4H_\theta\ge13t/16-1$. If $\Delta\ge0$, the positivity of
both coefficients forces $\mu=V=0$, and \eqref{eq:core} then forces
$\Delta=0$. For $\Delta<0$ multiply by eight and use $B_*<80/t$.
This proves \eqref{eq:surplus-large}.

To obtain \eqref{eq:tau}, set $T=t/2$ and $a=1/4$.
The lower bound on edge charge still holds. At $h=3$ we have
$P_3\le1/8<3T/t-1$, and for $h\ge4$ the required bound is nonpositive.
Thanks to the cumulative estimate \eqref{eq:smooth}, the denominator
$d_k=t/2-k-1/4$ in \eqref{eq:prefix} is still at least $1/4$ for
all $k<T$, including odd $t$. Set
$g(x)=(t/(2(t-x)))^3$ and $w_k=\theta_k g(k)/(C_1s_k)$.
The integral comparison for \eqref{eq:alloc} still applies.
Since $s_k g(k)=t^3/(8s_k^2)\ge t/8$,
\[
 B_*=\sum_{k<T}\frac{C_1\theta_k}{s_k g(k)d_k}
 \le \frac{120}{t}\sum_{k<T}\frac1{d_k}
 \le \frac{120}{t}(4+H_t).
\]
For the last bound, the final term is at most four and each earlier
denominator increases by one. Thus $8(a-B_*/16)$ is at least the
coefficient in \eqref{eq:tau}. Since $H_\theta\le1$, the same
argument as for \eqref{eq:surplus-large} proves \eqref{eq:tau}
whenever the displayed variance coefficient is positive.
\end{proof}

For example, if $D_0=2\log M-t$ is bounded and $\bar r\ge N/4$,
then \eqref{eq:surplus-large} gives the explicit estimate
\[
 0\le\bar r-N/4\le\frac{N D_0}{2t(13t/16-1)}
 \qquad (t\ge40).
\]
This is an explicit $O(N/t^2)$ bound for a bounded gap.
Theorem~\ref{thm:endpoint} will improve it to $o(N/t^2)$.

\subsection{The optimal asymptotic variance coefficient}
\label{sec:optimal-asymptotic}

The preceding bounds are useful at explicit values of $t$. To find
the limiting coefficient we need to use the early rule for almost
all the reveals. The estimate based only on the length of the
prefix stops near $t/2$. Instead we count neighbours that still
have the same prefix as the sampled vertex.

\begin{theorem}\label{thm:four}
Let $\bar r\ge N/4$, with no equality requirement on the individual
matching sizes. Use $M=N$ for a bipartite graph and $M=2N$ otherwise.
As $t\to\infty$, uniformly over these graphs,
\[
      2m+\bigl(4-O(t^{-1/3})\bigr)(V+m\mu)\le 2\log M .
\]
At $r=N/4$, the supremum of coefficients valid for all sufficiently
large $t$ is $4$, for both the general and the bipartite bound.
For every $t\ge10$ the coefficient $4$ itself fails even with
the larger right side $2\log(2N)$.
\end{theorem}

\begin{proof}
Work on $B$ as in Section~\ref{sec:interp}. Write
\[
 X=d-t/2,\qquad P=V+m\mu,\qquad
 Q=\frac1M\sum_e(h_e-2)_+ .
\]
Then $\mathbb E W^2=\mathbb E X^2=V+\mu^2\le P$ and
$\mathbb E|X|\le2P$ since $2X$ is integral. The number of edges with
$h_e=1$ is $M(P+Q)$ by the edge sum in Section~\ref{sec:interp}.
The number with $h_e\ge3$ is at most $MQ$.

Put $r_0=\lceil t^{2/3}\rceil$ and use the early
rule for exactly $T=t-r_0$ steps. We consider
only sufficiently large $t$. Use $a=T/(2t)$,
$S=R/4+\sum_{k<T} A_k$, and
$Z=-\frac12\sum_{k<T}\mathbb E[y_k W]/s_k$ as before. Write
$H=\sum_{k<T}1/s_k\le H_t$.
The expected charge of an edge is at least
\[
             \tfrac12+a(2-h_e)+(h_e-2)_+/12 .
\]
For $h_e=1,2$ this is the earlier bound. For $h_e=3$ use
$1/(2h_e)=1/6$ and $a\ge5/12$; for $h_e\ge4$ the expression is
nonpositive. The two charging rules, retaining the exact covariance
$2s_k\mathbb E z_I=\mu-\mathbb E[y_kW]$, give
\begin{equation}\label{eq:four-charge}
              m/4+aP+Q/12+S\le (\log M)/4+H\mu/2+Z .
\end{equation}

\paragraph{How much mass can small prefix classes carry?}
Let $U$ be a uniform set of $s=t-k>r_0$ unexposed coordinates.
Within the layer of fixed $W(v)$, let $n_U(v)$ count vertices
agreeing with $v$ on $U^c$. Put
\[
 F_s(u)=\mathbb E_{U,v}\big[|X(v)|\mathbf1_{\{\log n_U(v)\le u\}}\big],
 \qquad p_s=\frac{s(s-1)}{t(t-1)},\qquad u_s=p_st/8 .
\]
We will prove
\begin{equation}\label{eq:small-nodes}
    F_s(u_s)=O((P+Q)/\sqrt t),\qquad u_s\ge s^2/(16t).
\end{equation}
Write $d_2(v)$ for the number of incident edges with $h_e=2$ and
$d_{2,U}(v)$ for the number with both differing bits in $U$.
Such edges preserve $W$. In a class of size $n$ counted by $n_U$,
all internal edges have $h_e=2$. Counting them by first separation
on $U$ gives $2e_{\rm int}/n\le\log n$: the success probability is
$1/2$ and the remaining covariance sum vanishes at every split
because the bit sum is fixed. As $|X|=|W|$ is constant there,
\[
 \mathbb E[|X|d_{2,U}\mathbf1_{\{\log n_U\le u\}}]\le uF_s(u).
\]

For fixed $U$ and a pair of indices $J$, forgetting the exposed
positions in $J$ merges at most four classes within a layer.
Consequently the mean of $n_{U\cup J}/n_U$ over a uniform vertex
of \emph{each} layer is at most four: a merged class contributes
its size times the number of nonempty parts. Call a vertex good
for $U$ if $n_{U\cup J}\le t^4n_U$ for all $J$ simultaneously.
By Markov and a union bound the bad fraction in each layer is at
most $2/t^2$.

For a fixed oriented incidence of an $h_e=2$ edge let $J$ be its
differing pair. Add $J$ to $U$, then discard $|J\setminus U|$
uniformly chosen elements outside $J$. By symmetry the result $U'$
is a uniform $s$-set conditional on containing $J$. If the vertex was
good and $\log n_U\le u$, then $n_{U'}\le n_{U\cup J}\le t^4n_U$.
Consequently, with $b=4\log t$ and this endpoint fixed,
\[
 p_s\Pr_U(\log n_U\le u,\ {\rm good})
      \le\Pr_U(J\subseteq U,\ \log n_U\le u+b).
\]
Weight by $|X|/M$, sum over oriented incidences and apply the
internal-edge bound:
\[
 p_s\mathbb E[|X|d_2\mathbf1_{\{\log n_U\le u,\ {\rm good}\}}]
       \le (u+b)F_s(u+b).
\]
This coupling avoids assuming that edge survival is independent
of the class size.

Put $d_{\ne2}=d-d_2$. By the edge counts above,
$\mathbb E[|X|d_{\ne2}]\le\sqrt{2tP(P+2Q)}\le\sqrt{2t}(P+Q)$.
The bad vertices contribute at most $(2/t)\mathbb E|X|$ to
$\mathbb E[|X|d_2]$. Substituting $d_2=t/2+X-d_{\ne2}$, we obtain
\[
 F_s(u)\le \frac{2(u+b)}{p_st}F_s(u+b)+O((P+Q)/\sqrt t).
\]
Start at $u_s$ and iterate $\lceil\log t\rceil$ times. Every
multiplier is at most $1/2$ for sufficiently large $t$, since
$p_st\ge t^{1/3}$ and the total shift is $O(\log^2 t)$.
Now $F_s(\infty)\le2P$ proves \eqref{eq:small-nodes}.

\paragraph{The covariance sum.}
Since $m_k\ge n_U$, the estimate
$\mathbb E[y_k^2\log m_k]\le15sA_k+R$ gives
\[
 |\mathbb E[y_kW]|
 \le F_s(u_s)+\sqrt{P(15s A_k+R)/u_s}.
\]
Sum after division by $2s$. By \eqref{eq:small-nodes},
$\sum_{s>r_0}1/(su_s)=O(t/r_0^2)$ and
$\sum_{s>r_0}1/(s\sqrt{u_s})=O(\sqrt t/r_0)$.
Cauchy--Schwarz on the $A_k$ terms, followed by completing squares
for $\sqrt{\sum A_k}$ and $\sqrt R$, yields
\[
 |Z|\le S+O(Pt/r_0^2)+O\big(H_t(P+Q)/\sqrt t\big).
\]
In \eqref{eq:four-charge}, $H\mu/2\le H_tP/t$ and
$a=1/2-O(t^{-1/3})$. The $Q/12$ term absorbs the error involving
$Q$ for large $t$. Multiplication by eight proves the bound.

\paragraph{Sharpness.}
For each integer $s\ge2$ let $t=s^2-1$, $u=s(s-1)/2$ and
$w=s(s+1)/2$. Use all $u$- and $w$-subsets of $[t]$ and join
$S$ by colour $i\in S$ to $S^c\cup\{i\}$. Since $u+w=t+1$ this
is an involution between the layers. Singleton intersections and
symmetry give induced matchings of equal size. The two degrees are
$u,w$ with frequencies in ratio $w:u$, so
\[
 m=\frac{2uw}{u+w}=\frac t2,\qquad
 V=m\big((u+w)/2-m\big)=t/4,\qquad
 N=\binom{t+1}{u}.
\]
In particular $r=N/4$; $s=3$ is the 84-vertex example.
Stirling's formula gives $\log N=t-\tfrac12\log t+O(1)$.
Even for $M=2N$, the ratio $(2\log M-t)/V$ is
$4-(4\log t)/t+O(1/t)$, strictly below $4$ for large $s$.

In fact for every $t\ge10$, use the same construction with
$u=\lfloor(t+1)/2\rfloor$ and $w=t+1-u$, taking distinct copies
of the layers when $u=w$. Each colour has $r=\binom{t-1}{u-1}$
edges. The order before padding is $\binom{t+1}{u}\le4r$ because
$4uw\ge t(t+1)$. Add isolates up to $N=4r$. Every edge still
has $h_e=1$, so the edge sum gives $V=t/4$. Since the central
binomial probabilities are nonincreasing (by successive ratios),
\[
     \frac{2N}{2^t}
      =\frac{4\binom{t-1}{\lfloor(t-1)/2\rfloor}}{2^{t-1}}
      \le \frac{4\binom94}{2^9}=\frac{63}{64}<1.
\]
Thus even $2\log(2N)<2t=t+4V$.
\end{proof}

\subsection{Stronger uniform coefficients from the degree lattice}
\label{sec:lattice}

The proof of Theorem~\ref{thm:main} also gives a bound on the slack
at the second reveal, used in Section~\ref{sec:even-gap}. For the
variance alone we can improve its constants. We use the fact that
the possible values of $W$ are spaced by one even when $t$ is odd.

\begin{theorem}\label{thm:lattice}
Under the hypotheses of Theorem~\ref{thm:main},
\[
 t+\tfrac98 V\le 2\log(2N),\qquad
 t+V\le 2\log N\quad\text{if the graph is bipartite}.
\]
Thus $9/8\le\kappa_*\le\log(21/2)$; for the analogous bipartite
constant the interval is $[1,4/3]$.
\end{theorem}

\begin{proof}
Here $m=t/2$. Write $a_k=\mathbb E y_k^2$,
$z_k^*=-\mathbb E[y_kW]$ and $u_k=\mathbb E[W\mid\mathcal F_k]$.
For the double cover put $\eta=0$, and in the direct proof keep
$\eta=\mathbb EY$. Put $P=t^2\eta^2/4=(\mathbb EW)^2\le V$.

\paragraph{A covariance estimate.}
For conditionally independent copies in a node,
$|(Y-Y')(W-W')|\le 2(W-W')^2$, as $W-W'$ is integral.
Thus $|\operatorname{Cov}(Y,W\mid\mathcal F_k)|
\le2\operatorname{Var}(W\mid\mathcal F_k)$.
Since $\mathbb E[YW]=0$, averaging gives
$\mathbb E u_k^2\le V-z_k^*/2$. Subtract the means in
$-\mathbb E[y_ku_k]$ to obtain
\[
 z_k^*-2P/t\le
 \sqrt{(a_k-\eta^2)(V-P-z_k^*/2)}.
\]
Multiply by $h=1-\lambda/2$ for $0<\lambda\le2$, and apply
$h\sqrt{AB}\le h^2 A/(4\lambda)+\lambda B$. Rearranging gives
\begin{equation}\label{eq:lattice-z}
 z_k^*\le\lambda V+\frac{h^2}{4\lambda}a_k
            -P\lambda\left(1-\frac{h}{t\lambda}\right)^2 .
\end{equation}
Crucially the first two steps in Section~3.2 cost at most $b_0P$,
where $b_0=t^{-2}+1/(t(t-1))$, before replacing $P$ by $V$.

\paragraph{A stronger prefix estimate.}
In this proof put $d_k=t/2-k$. We claim, for $d_k>0$,
\begin{equation}\label{eq:lattice-prefix}
 d_ka_k\le15s_kA_k+2R+(8+40/d_k)\sum_{i<k}A_i+2\Delta_+ .
\end{equation}
We prove two scalar bounds. First, for $\chi(y)=2(1-\sqrt{1-y^2})$,
\[
             15D(p,q)\ge\chi(2p-1)h_2(q).
\]
By convexity of $\chi$ it suffices to check $p=0,1-q,1$.
Only the middle point is nontrivial. Setting $v=2\sqrt{q(1-q)}$,
$x=\sqrt{1-v^2}$, we need $h_2((1-x)/2)\ge15v^2/(7+8v)$.
The derivative in $v$ of the difference has the sign of
\[
 F(v)=\operatorname{arctanh}x-x(\ln2)\frac{15(14+8v)}{(7+8v)^2}.
\]
Here $vx F'(v)=-1+(\ln2)P_0(v)$ with
$P_0(v)=90v(28+27v)/(7+8v)^3$. Its derivative $P_0'$ has the sign
of $196-70v-216v^2$, and $P_0(1)=22/15>1/\ln2$.
Thus $F$ first decreases and then increases, with limits $+\infty$
and $0$ at the two ends. The difference first increases and then
decreases and is zero at both ends. This proves the first bound.

Second, for $d>0$ let
\[
 f_d(z)=
 \begin{cases}
 0&z\le0,\\
 z^2&0\le z\le d,\\
 2dz-d^2&z\ge d.
 \end{cases}
 \qquad
 \mathbb E[f_d(z+U-1)-f_d(z)]\le(40+8d)D(p,q).
\]
To verify the inequality, write $b=\min(q,1-q)$ and
$l=-\log(2b)$, treating $b=0,1/2$ separately where the bound is
immediate. The increment has expectation at most
\[
                  \min\{bl^2/(1-b),\,2dbl\}.
\]
The second bound uses the Lipschitz constant. For the first, when
$0\le z\le d$ bound the expectation by
$b(z+l)^2+(1-b)(z-\log(2(1-b)))_+^2-z^2$.
Before the positive part turns on this quadratic is at most
$bl^2/(1-b)$; afterwards the slope is $2\mathbb E(U-1)\le0$.
For $z\le0$ use $bl^2$, and for $z\ge d$ the increment is
nonincreasing in $z$.

For $b\ge1/8$, we have $(1-b)h_2(b)\ge7/16$ by concavity on
$[1/8,1/2]$ and $h_2(1/8)>1/2$. By $u\ln^2 u\le(u-1)^2$,
$bl^2\le(1-2b)^2/(2\ln^2 2)$. Hence the first bound is at most
$40\beta(q)$, using $15\beta(q)\ge(1-2b)^2h_2(b)$ and $\ln2>9/13$.
For $b\le1/8$, $l\ge2$ and
\[
 bl-4\beta(q)=3b-4b^2+(1-b)\log(1-b)\le8b/5,
\]
using $\ln(1-b)\le-b$ and $\ln2<25/36$.
The maximum over $d\ge0$ of $\min\{bl^2/(1-b),2dbl\}-8d\beta(q)$
occurs at zero or at the intersection. Dividing that maximum by
$\beta(q)$ gives at most
\[
 \frac{bl^2}{1-b}\frac{(bl-4\beta(q))_+}{bl\beta(q)}
 \le\frac{32l}{5(1-b)(l-8/5)}\le256/7<40 .
\]
This proves the second scalar bound.

Fix $k$ and keep $d=d_k$ fixed throughout the first $k$ steps.
At their end put $z=L-\log m_k-k$. Since
$\chi(y)-y^2=\chi(y)^2/4$ and
$\max_{0\le u\le2}(uz-du^2/4)=f_d(z)/d$,
\[
 dy_k^2\le\chi(y_k)\log m_k+f_d(z)/d+2\Delta_+ .
\]
For the first term use the remaining-string entropy as in
\eqref{eq:prefix}, now with $\chi\le2$ and the first scalar bound.
For the second telescope the second scalar bound from $f_d(0)=0$.
This proves \eqref{eq:lattice-prefix}.

\paragraph{Exact certificates.}
For $6\le t\le79$ take $T=2t/5$ through $t=25$ and $T=13t/32$
thereafter. We recheck the edge charge of Lemma~\ref{lem:charging}
for this choice. Start at $j=3$ in the cover, $j=2$ for a direct
bipartition. In descending order on $j\le k<T$ put
\[
 c_k=8+40/d_k,\qquad
 w_k=\frac{\theta_k-\sum_{i>k}c_iw_i}{15s_k},\qquad
 B_k=\frac{2s_kw_kd_k}{\theta_k}.
\]
Use zero weights elsewhere. Starting at $\lambda=2$ iterate
$\lambda\gets(1+4B_k-\lambda/4)^{-1}$ three times and round
\emph{up} to a multiple of $10^{-9}$ to obtain $\lambda_k$.
The file \texttt{check\_lattice.py} verifies with exact fractions
that $w_k>0$ on this range, $\sum w_k\le1/8$,
$15s_iw_i+\sum_{k>i}c_kw_k\le\theta_i$ also before the start,
and
\[
  0<\lambda_k\le2,\qquad (1-\lambda_k/2)^2\le4B_k\lambda_k.
\]
Thus $\sum w_kd_ka_k\le S+\Delta_+/4$. In
$Z=\sum_{k<T}\theta_k z_k^*/(2s_k)$, the $a_k$ terms of
\eqref{eq:lattice-z} cost at most this sum. Let
\[
 C=\sum_{j\le k<T}\frac{4\theta_k\lambda_k}{s_k},\qquad
 E=8b_0-\sum_{j\le k<T}\frac{4\theta_k\lambda_k}{s_k}
             \left(1-\frac{1-\lambda_k/2}{t\lambda_k}\right)^2 .
\]
The other terms, including the beginning, cost at most
$(CV+EP)/8$. Hence \eqref{eq:finalcoef} holds with
$\kappa=4T/t-C$ in the cover and $\kappa=4T/t-C-E_+$ in the direct
case. The minimum values of $\lfloor10^8\kappa\rfloor$ are
$112896019$ at $t=16$ and $101117002$ at $t=11$, respectively.
Both exceed the targets after rescaling. For $t\ge80$ use
$13/8-40/t\ge9/8$ from Theorem~\ref{thm:main}.

\paragraph{Small cases.}
For $t\le4$ use $V\le t/4$, $4\mid N$, and the fact that a bipartite
graph with $t=N=4$ is $K_{2,2}$. At $t=5$ take $T=2$; the same
edge charge holds ($P_3=1/10$). In the cover $Z=0$, giving
coefficient $8/5$. In the direct case $N=4$ is impossible, and
for $N\ge12$ we have $5+V\le25/4<2\log N$. For $N=8$ each shore
has at least three vertices: if one has two, both of its vertices
see every colour, forcing degrees at most one across the shore,
contrary to ten edges. Thus $|\eta|\le1/4$ and
$Z\le b_0 P\le9/256$. Now \eqref{eq:core} gives
$V\le5(1/8+9/256)=205/256<1$, as needed.
\end{proof}

\section{A discrete gap for regular graphs}
\label{sec:regular-gap}

The distance layers in the proof of Fox, Huang and Sudakov
\cite[proofs of Theorems~3.4 and~1.3]{L} distinguish two types of edges according
to their colours at the root.  We retain the slack in these layer counts
and sum them with a generating function.  The resulting identity detects
a local obstruction in the second layer.  If the obstruction is absent
at every root, the graph covers a cube.  This gives a quantitative gap
above the equality case classified in \cite[Theorem~1.2]{JX}.

\begin{theorem}[Regular order gap]
\label{thm:regular-gap}
Let $d\ge 2$ and put
\[
  \gamma_d=2\int_0^1\frac{z(1-z)}{(1+z)^d}\,dz.
\]
Let $H$ be a finite nonempty simple $d$-regular bipartite graph on $M$
vertices whose edges are partitioned into $2d$ induced matchings.
Then either $H$ is the cube $Q_d$ with its usual colouring by direction
and the bit at the even endpoint, up to relabelling, or
\[
                      M\ge 2^d(1+\gamma_d).
\]
In particular, if $G$ is a regular $(N/4,2d)$-Ruzsa--Szemer\'edi graph,
then either $d$ is odd and $G$ is the coloured antipodal quotient of
$Q_d$, or
\[
                      N\ge 2^{d-1}(1+\gamma_d).
\]
Here $\gamma_d\sim 2/d^2$ as $d\to\infty$.
\end{theorem}

\begin{proof}
Use the incident-colour string $b(v)$ on the left shore of $H$ and its
complement on the right.  Every string has weight $d$.  On an edge
directed from left to right exactly one bit drops from $1$ to $0$,
the edge colour, since the two endpoints share only that colour.
Exactly one other bit rises from $0$ to $1$.  Call these two coordinates
the exchange pair of the edge.

Fix a root $x$ and work in its connected component.  Write $V_i$ for
the vertices at graph distance $i$ from $x$ and $n_i=|V_i|$.  For
$v\in V_i$ put
\[
 j(v)=\tfrac12\bigl|\{c:b_c(v)\ne b_c(x)\}\bigr|,
 \qquad
 a_i=\sum_{v\in V_i}\bigl(i-j(v)\bigr).
\]
Each step changes two bits, so $j(v)\le i$ and $a_i\ge0$.
Mark an edge at an endpoint $v$ if its colour $c$ satisfies
$b_c(v)\ne b_c(x)$.  Each edge is marked at exactly one end.
At a left vertex the marked colours are those with bit $1$ at $v$ and
$0$ at $x$.  At a right vertex they have bit $0$ at $v$ and $1$ at $x$.
Both counts equal $j(v)$ by equality of the string weights.

All edges join consecutive layers by bipartiteness.  Let $e_i$ count
the edges between $V_i$ and $V_{i+1}$ marked at their $V_i$ endpoint,
and put $e_{-1}=0$.  There are $(d-i)n_i+a_i$ unmarked incidences
in $V_i$.  Of these, $e_{i-1}$ go back to $V_{i-1}$, and the rest go
forward to the marked incidences in $V_{i+1}$ that point back to $V_i$.
Consequently
\[
  (i+1)n_{i+1}=(d-i)n_i+a_i+a_{i+1}-e_{i-1}+e_{i+1}
  \qquad(i\ge0).
\]
Here $a_0=e_0=0$.  Also $a_1=e_1=0$, since at every neighbour the
unique marked incidence goes back to the root.

Let $F(z)=\sum_{i\ge0}n_i z^i$, $A(z)=\sum_{i\ge0}a_i z^i$ and
$E(z)=\sum_{i\ge0}e_i z^i$.  These are polynomials.  Multiplying the
recurrence by $z^i$ and summing gives
\[
  (1+z)F'(z)-dF(z)
    =(1+z^{-1})A(z)+(z^{-1}-z)E(z).
\]
Dividing by $(1+z)^{d+1}$ and integrating from $0$ to $1$, using
$F(0)=1$, yields the identity
\begin{equation}
 \label{eq:regular-layer-gap}
 \frac{F(1)}{2^d}-1
   =\int_0^1\frac{A(z)+(1-z)E(z)}{z(1+z)^d}\,dz .
\end{equation}
The integrand extends continuously to zero.  Every term on the right
is nonnegative.  Since $n_1=d$, the recurrence at $i=1$ gives
\[
  a_2+e_2=2\left(n_2-\binom d2\right).
\]
If this quantity is positive at even one root, it is at least two.
Then $A(z)+(1-z)E(z)\ge2z^2(1-z)$ on $[0,1]$ at that root, and
\eqref{eq:regular-layer-gap} gives the claimed gap since $M\ge F(1)$.

It remains to consider $a_2=e_2=0$ at every root.  Each vertex of
$V_2$ then has exactly two marked incidences, both pointing to $V_1$.
It has no unmarked incidence pointing to $V_1$ because $e_1=0$.
Thus every path of length two with distinct endpoints lies on a
unique four-cycle, and the endpoints of that path have strings at
Hamming distance four.

At any vertex the exchange pairs of its incident edges are disjoint.
Indeed, the Hamming distance between the strings at two distinct
neighbours is the size of the symmetric difference of the corresponding
pairs, which is four.  These $d$ pairs therefore partition the $2d$
coordinates.  To see how this partition propagates, let $x,u,w,v,x$
be a four-cycle and let $P,Q$ be the exchange pairs on $xu,xv$.
The coordinates on which $w$ differs from $x$ form a set of size four
containing $P$ and $Q$, since each of the two length-two paths from
$x$ to $w$ changes four distinct bits.  This set must be $P\cup Q$.
It follows that the exchange pairs on $uw$ and $vw$ are $Q$ and $P$,
respectively.  Applying this to $xu$ and each other edge at $x$ shows
that the partitions at $x$ and $u$ coincide.  Hence the entire
component uses one fixed partition.

Each pair has one bit of each value at every vertex, as it occurs on an
incident edge.  Reading one bit from each pair now maps the component
to $Q_d$, bijectively on the neighbourhood of every vertex.  The image
contains all neighbours of each of its vertices, hence is the whole cube.
Above two adjacent cube vertices the edges in their direction give a
bijection between the two fibres.  All fibres thus have the same size,
and each component has order a positive multiple of $2^d$.
Since $\gamma_d\le 2\int_0^1z(1-z)\,dz=1/3$, the only remaining case
below the claimed gap is a single component with fibres of size one.
This is an isomorphism.  Complementing one chosen bit if needed makes
the left shore even.  The unique bit dropping from $1$ to $0$ on each
edge recovers the stated colouring.

For $G$, apply the result to its bipartite double cover, with $M=2N$.
In the cube case the involution exchanging the copies of each vertex
complements every bit, so it is the antipodal map and exchanges
parities.  Thus $d$ is odd and the quotient is as stated.
Finally, after the substitution $u=dz$, the integrand for $d^2\gamma_d$
on $[0,d]$ is $2u(1-u/d)(1+u/d)^{-d}$.  Extended by zero, it is
bounded by $2u\exp(-u/2)$ and converges pointwise to $2u\exp(-u)$.
Dominated convergence gives the limit $2$.
\end{proof}

\section{An order gap when the mean degree is even}
\label{sec:even-gap}

For $t=2d$ the equality classification of \cite[Theorem~1.2]{JX}
forces $d$ to be odd. When $d$ is even we obtain a quantitative gap
without assuming regularity. The key is to use the loss at the second
reveal to pair the colours before discarding any vertices.

\begin{theorem}\label{thm:even-gap}
Let $d\ge2$ be even. If a simple graph $G$ on $N$ vertices decomposes
into $2d$ induced matchings of $N/4$ edges each, then
\[
                   \log(2N)-d\ge\frac{1}{14d^2}.
\]
\end{theorem}

\begin{proof}
Put $\delta=\log(2N)-d$ and $X_v=\deg_G(v)-d$.
By \eqref{eq:gen}, $V=N^{-1}\sum_v X_v^2\le8\delta/3$.
For $d=2$ the assertion follows from $N\ge4$, so assume $d\ge4$.
Use the double cover and the notation of Section~\ref{sec:quarter}.
Here $\Delta=-\delta\le0$ and $b_0=0$. By \eqref{eq:core} and the
Cauchy--Schwarz estimate preceding \eqref{eq:finalcoef},
\[
 \frac{\delta}{4}\ge S+aV-\frac12\sqrt{VB_*S}
 \ge \left(1-\frac{B_*}{16a}\right)S=\frac{\kappa}{8a}S .
\]
The second inequality follows by completing the square in $\sqrt V$.
Since $\theta_1=1$, $\kappa>3/4$ and $a\le13/64$, we have
$A_1\le S\le13\delta/24$.

For colour $i$ let $U_i$ be the set of its endpoints. For $i\ne j$ put
\[
       m_{ij}=|U_i\cap U_j|,\qquad r_{ij}=1-4m_{ij}/N .
\]
An edge of colour $i$ has at most one endpoint in $U_j$ by inducedness,
so $0\le r_{ij}\le1$. Each $U_i$ has size $N/2$. Thus either outcome
of the first bit $i$ leaves the two shores equally likely, and the
conditional mean $q$ of the second bit $j$ is $(1\pm r_{ij})/2$.
Indeed, both $U_i\cap U_j$ and the complement of $U_i\cup U_j$ have
size $m_{ij}$. Since $h_2(q)\ge4q(1-q)$,
\[
 D(1/2,q)=\tfrac14\bigl(h_2(q)-1+r_{ij}\bigr)
           \ge\tfrac14 r_{ij}(1-r_{ij}).
\]
Averaging over ordered pairs gives
\[
 P:=\sum_{i\ne j}r_{ij}(1-r_{ij})
       \le4t(t-1)A_1\le(26/3)d^2\delta.
\]

Suppose $\delta<1/(14d^2)$, so $P<13/21$ and $\delta<1/224$.
Summing $m_{ij}$ over $j\ne i$ counts $\deg_G(v)-1$ at each
$v\in U_i$. Consequently
\[
 \sum_{j\ne i}r_{ij}=1-\frac4N\sum_{v\in U_i}X_v.
\]
This row sum differs from one by at most $4V$, since the integers
$X_v$ satisfy $|X_v|\le X_v^2$. Round each $r_{ij}$ to one if
$r_{ij}>1/2$ and to zero otherwise. The rounding error is at most
$2r_{ij}(1-r_{ij})$. Since $P$ counts both orders, the sum of these
errors in one row is at most $P$. Each rounded row sum therefore differs
from one by at most $P+4V<13/21+1/21<1$, so it equals one. By symmetry the
ones give a pairing $\mathcal P$ of the colours. On a paired entry
$1-r_{ij}\le2r_{ij}(1-r_{ij})$. As $P$ counts both orders,
\[
                 m:=\sum_{\{i,j\}\in\mathcal P}m_{ij}\le NP/4.
\]

Let $U$ consist of the vertices incident with exactly one colour in
each pair. Put $g=|U|$ and $C=e(U,V(G)\setminus U)$. For a fixed
pair write $A=U_i\cap U_j$ and $B=V(G)\setminus(U_i\cup U_j)$.
Both sets have size $m_{ij}$, so $g\ge N-2m$. At a vertex in $A$
all edges except those of colours $i,j$ must go to $B$. Thus
$e(A,B)=(d-2)m_{ij}+\sum_{v\in A}X_v$. At most $2m_{ij}$ edges
join $A$ to $U$, while at most $\sum_{v\in B}\deg_G(v)-e(A,B)$
join $B$ to $U$. Summing over pairs counts every cut edge at least
once. Each vertex occurs in $X_v$ more sets of type $A$ than of
type $B$, since its degree is $d+X_v$. We conclude that
\[
           C\le 4m-\sum_v X_v^2\le NP<2N/3.
\]

For $v\in U$ let $u(v)\in\mathbb F_2^d$ record its colour choice
in each pair. Adjacent vertices in $U$ agree only in the pair $i$
containing the edge colour. Their labels differ by $\mathbf1+e_i$,
where $e_i$ is the $i$th unit vector. Since $d$ is even, the map
$u\mapsto u+(\sum_j u_j)\mathbf1$ sends this difference to $e_i$.
With these new labels each edge of $G[U]$ flips one bit and at each
vertex at most one edge flips any given bit.

Split $U$ successively by these bits. At a split of $s$ vertices
into parts of sizes $qs$ and $(1-q)s$, at most
$s\min(q,1-q)\le s h_2(q)/2$ edges cross the split. Each edge is
counted once. Since $s h_2(q)=s\log s-qs\log(qs)-(1-q)s\log((1-q)s)$,
the sum telescopes to give $2|E(G[U])|\le g\log g$, even if labels
repeat. Every vertex in $U$ has degree $d$ in $G$, so
\[
 C=dg-2|E(G[U])|\ge g(d-\log g)
    \ge N(1-P/2)(1-\delta)>\frac{29}{42}\frac{223}{224}N>2N/3,
\]
a contradiction.
\end{proof}

\section{Surplus at a bounded distance from the endpoint}
\label{sec:endpoint}

The fixed-$c$ result cannot simply be continued to the next scale at
$c=2$. In fact a bounded gap does not permit a surplus of order
$N/t^2$. We allow unequal matching sizes. As before, $M=N$ in the
bipartite case and $M=2N$ otherwise.

\begin{theorem}\label{thm:endpoint}
Suppose $\bar r\ge N/4$. Put $d=t/2$, $L=\log M$,
$D=1+(L-d)_+$ and $K=(\log t)^{1/6}$. For all sufficiently large $t$,
\[
              D\le K\quad\Longrightarrow\quad
              t\mu=O(D/K),\qquad \mu=2t(\bar r-N/4)/N .
\]
Consequently a bounded $2L-t$ forces $\bar r-N/4=o(N/t^2)$.
More generally, $\bar r-N/4=\Omega(N/t^2)$ requires
$2L-t=\Omega((\log t)^{1/6})$.
\end{theorem}

Here is the idea. If two bits are exchanged on an edge, exposing
the missing colour first prevents the edge from being counted at
its own colour. Unless that bit has become predictable, this costs entropy
slack. We use this observation to find many pairs \emph{locally},
without assuming a common pairing of the colours on the whole graph.
To sum their contributions we need to control the variation of the
number of pairs along edges. This is why we average over a range of
prefix lengths. Finally we truncate the degree offsets, so a small
exceptional set need not have bounded degrees.

\subsection{Two consequences of the charging argument}

Work on the bipartite graph $B$ from Section~\ref{sec:interp}.
Write $d_v=\deg_B(v)$, $X=d_v-d$, $W=YX$, and direct edges from left
to right. Thus $W(v)-W(w)=2-h_e$ on $e=vw$. We call an edge
\emph{ordinary} when $h_e=2$; its exchange pair is the set of its
two differing coordinates. Expectations over vertices are uniform
unless otherwise specified. For $0\le g\le1$ on the vertices put
\[
 \mathcal V(g)=\frac1M\sum_{vw}|g(v)-g(w)|,\qquad
 J(g)=\frac1M\sum_{e=vw}\min(g(v),g(w))(2-h_e).
\]
Also put $P=J(1)=V+m\mu$ and $Q=M^{-1}\sum_e(h_e-2)_+$.
We will use
\begin{align}
 J(g)&\le C\big(D\mathbb E g+\mathbb E[g|X|]+\mathcal V(g)\big),
                                                   \label{eq:weighted-cut}\\
 P+Q+\sum_{k<\lceil t/2\rceil}\mathbb E F_I&=O(D).
                                                   \label{eq:slack}
\end{align}
Here and below $C$ denotes an absolute constant, not necessarily
the same at each appearance. At a prefix node and an unexposed
coordinate $i$, let $G_i$ be the number of internal edges of colour
$i$ divided by the size of the node. The actual slack is
\[
 F_i=h_2(q_i)/4+z_i-G_i
     =\beta(q_i)+(1-q_i)u_i^++q_i u_i^-,
 \qquad \beta(q)=h_2(q)/4-q(1-q),
\]
where $u_i^+,u_i^-$ are the proportions of the node consisting of
left and right endpoints, respectively, of colour $i$ whose partner
is outside the node. Indeed, subtract $G_i$ from both available
endpoint proportions in Section~\ref{sec:interp} and average the
results with weights $1-q_i,q_i$.
In \eqref{eq:slack}, $I$ is the next coordinate after $k$ reveals.

To verify the two estimates, take $T=\lceil t/2\rceil$, $a=T/(2t)$.
The edge charge is at least $1/2+a(2-h)+(h-2)_+/16$ in expectation.
At $h=3$ use $P_3\le1/8$ as in Section~\ref{sec:larger}, at $h=4$
use $1/8$, and at larger $h$ the expression is nonpositive.
Give each edge weight $\min(g(v),g(w))$. The endpoint counts in
the two charging rules are still upper bounds if each vertex has
mass $g(v)$. Indeed every counted edge uses at most that mass at
either end. Use the conditional probabilities for this measure,
normalized if nonzero. The sum of the conditional entropies is at
most $L$, and the early covariance at step $k$ is bounded above by
the weighted mean of $|X|$ divided by $t-k$, since $|W|=|X|$.
The late cancellation within a layer is unchanged. As
$2\min(x,y)=x+y-|x-y|$ and $\sum_{k<T}1/(t-k)\le2$, comparison gives
\[
 \tfrac14\mathbb E[g d_v]-\tfrac14\mathcal V(g)+aJ(g)
       \le (L/4)\mathbb E g+2\mathbb E[g|X|].
\]
This proves \eqref{eq:weighted-cut}. For $g=1$ retain $Q/16$ and
the actual early slacks on the left. Since $m\ge d$ and
$\mathbb E X^2=V+\mu^2\le P$, completing the square in $\sqrt P$
proves \eqref{eq:slack}. In particular
\begin{equation}\label{eq:exceptional-edges}
 \mathbb E X^2=O(D),\qquad
 \frac1M\sum_{e:\,h_e\ne2}h_e=O(D),
\end{equation}
as the number of edges with $h_e=1$ is $M(P+Q)$.

\subsection{Local pairs from two successive reveals}

For now let $0<\theta<1/100$, $0<\tau\le 2^{-12}$, and $\theta t\ge10$.
Choose $k$ uniformly among the integers in $[\theta t,2\theta t]$
and $R$ uniformly among the $k$-subsets of coordinates. In this
section $R$ denotes an index set. Write $R^+$ for a uniform
$(k+1)$-subset with the same choice of $k$. Conditional probabilities
at a vertex $v$ refer to the node of vertices agreeing with $v$ on
the indicated set. For either $A=R$ or $A=R^+$,
\begin{equation}\label{eq:random-slack}
 \mathbb E_{v,A}\sum_{i\notin A}(F_i+z_i^2)=O(D/\theta).
\end{equation}
For the $F_i$ this follows by averaging \eqref{eq:slack}. For $z_i$,
the conditional mean square increment of the martingale $y_k$ on
reading $i$ is $4z_i^2/(q_i(1-q_i))\ge16z_i^2$, with zero increment
for a constant bit. The expected increments of the second moment
sum to at most one.

For each unordered pair $p=\{i,j\}$ consider two events at a vertex:
it is incident with an ordinary edge of exchange pair $p$, and its
bits $i,j$ are equal. Let $c_p,e_p$ be their respective conditional
probabilities given $R$ and the observed bits. Denote by $[x]_0^1$
the truncation to $[0,1]$. Define
\[
 a_p(v,R)=\mathbf1_{\{p\cap R=\varnothing\}}\,
       [8c_p-1]_0^1[2-2e_p/\tau]_0^1,\qquad
 A_p(v)=\mathbb E_R a_p(v,R).
\]
If $a_p>0$, the relevant ordinary edges stay in the node and form
a matching, since at a vertex only one of the two colours can be
incident on such an edge. Each bit of $p$ thus has both outcomes
with probability at least $c_p/2>1/16$. Moreover the pairs with
$a_p>0$ are disjoint. If $p'$ overlaps $p$ in one coordinate,
exactly one endpoint of each such $p$-edge has equal bits on $p'$,
so $e_{p'}\ge c_p/2>\tau$ when $p'$ is also unexposed. In particular
$\sum_{p\ni i} A_p(v)\le1$.

\begin{lemma}\label{lem:local-pairs}
For each ordinary edge $e$ let $p(e)$ be its exchange pair.
The total number of ordinary edges with $A_{p(e)}<9/10$ at either
end, summed over all pairs, is $O(MD/(\theta^2\tau))$.
The number of vertex-coordinate
incidences $(v,i)$ for which some $p=\{i,j\}$ has $A_p(v)\ge1/2$
and $b_i(v)=b_j(v)$ is
\[
                   O\left(\frac{MD}{\theta^2\log(1/\tau)}\right).
\]
\end{lemma}

\begin{proof}
First count ordinary edges of colour $i$ missing $j$ with both
coordinates unexposed. We show that the expected number of these
edges, summed over all colours, failing $a_{\{i,j\}}=1$ is
$O(MD/(\theta^2\tau))$.

We may discard edges at nodes with $q_i\notin[2/5,3/5]$ at expected
cost $O(MD/\theta)$: there $G_i\le\min(q_i,1-q_i)\le C\beta(q_i)$
by \cite[eq.~(3.2)]{JX}. For $q_i$ in the interval, the internal
\emph{ordinary} $i$-edges have density at least $1/6$ except at
expected cost $O(MD/\theta)$. Indeed $h_2(q_i)/4\ge6/25$, so failure
forces $F_i$, $|z_i|$ or the density of nonordinary $i$-edges to be
at least a positive constant. Apply \eqref{eq:random-slack} and
\eqref{eq:exceptional-edges}, using $G_i\le1$.

For an edge still under consideration put
$d_\ell=\Pr(b_i=\ell\mid b_j=\ell,\text{node})$ for $\ell=0,1$.
Both outcomes of $j$ occur, since the edge is internal. After adding
$j$ to $R$ the left and right endpoints are external at $i$ and
contribute respectively $d_0,d_1$ to the unmatched terms of $F_i$
before dividing by the new node sizes. More precisely, for fixed $k$,
\[
 \mathbb E_R\frac1M\sum_{\text{these edges}}(d_0+d_1)
 \le \frac{t-k}{k+1}
         \mathbb E_{v,R^+}\sum_{i\notin R^+} F_i .
\]
For a given edge the map $R\mapsto R\cup\{j\}$ is injective, and
the factor is $\binom{t}{k+1}/\binom tk$. At a fixed enlarged set
each endpoint at colour $i$ is charged at most once. Thus after
averaging over $k$ we can discard $d_0+d_1>\tau/2$ within the claimed
cost. Otherwise $e_p\le\tau/2$. Every internal ordinary $i$-edge
missing a coordinate other than $j$ has an endpoint with equal bits
on $p$, so $c_p\ge2(1/6-e_p)\ge1/4$. Hence $a_p=1$.
The score $A_p$ is identical at the two endpoints of a $p$-edge.
Since $\Pr(R\cap p\ne\varnothing)\le4\theta$, each edge with
$A_p<9/10$ fails the test with both coordinates unexposed with
probability at least $1/10-4\theta>0.06$. This proves the first assertion.

For the second assertion fix just one witness $j$ for each indicated
$(v,i)$ before sampling $R$. With probability at least $1/2$,
$a_p(v,R)>0$. After adding $j$, the observed outcome at $i$ then
has conditional probability at most $16\tau$, because the bits agree
at $v$. This time the ratio of the set counts is
$\binom tk/\binom{t}{k+1}=(k+1)/(t-k)\ge\theta$.
Thus a rare outcome at an unexposed $i$ has probability at least $\theta/2$
for a uniform $R^+$ with random $k$. On the other hand, for
$x=\min(q,1-q)\le16\tau$,
$\beta(q)\ge x(\tfrac14\log(1/x)-1)\ge c x\log(1/\tau)$
for an absolute $c>0$. Thus \eqref{eq:random-slack} bounds the
expected number of such rare outcomes at a uniform vertex by
$O(D/(\theta\log(1/\tau)))$. This proves the assertion.
\end{proof}

\subsection{Variation of the number of local pairs}

Put $w_p(v)=[\, (A_p(v)-2/3)/(4/5-2/3)\,]_0^1$ and
$n(v)=\sum_p w_p(v)$. The positive pairs are disjoint at each
vertex. Lemma~\ref{lem:local-pairs} and \eqref{eq:exceptional-edges}
give
\begin{equation}\label{eq:pair-deficit}
 0\le n(v)\le d,\qquad
 \mathbb E(d-n(v))=O(D/(\theta^2\tau)).
\end{equation}
Indeed, each ordinary edge with $A_p\ge9/10$ gives one unit at
each endpoint, and the mean degree is at least $d$. The expected
number of pairs at $v$ with $3/5\le A_p(v)\le 17/20$ is also
$O(D/(\theta^2\tau))$: they are disjoint from each other and from
the pairs with $A_p\ge9/10$.

\begin{lemma}\label{lem:variation}
With $\mathcal V$ defined by the same edge sum for real functions,
\[
 \frac{\mathcal V(n)}t
  =O\left(D\theta+\frac{D}{\theta^2\tau^2}
                       \sqrt{\frac{\log t}{t}}\right).
\]
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:local-pairs} once with \emph{fixed} parameters,
say $\theta=1/200,\ \tau=2^{-12}$. Retain the ordinary edges
with score at least $9/10$ for these fixed parameters. Their
exchange pairs at each vertex are disjoint, and the sum of $h_e$
on all discarded edges is $O(MD)$. We now use the original, variable
parameters for every score. On any edge $uv$,
\[
           |A_p(u)-A_p(v)|\le 2\theta h_{uv},
\]
since a prefix missing the differing coordinates gives the same
node. At most $t$ pairs have nonzero weight at either end, so the
discarded edges contribute $O(D\theta)$ to $\mathcal V(n)/t$.
On a retained edge a change of $w_p$ requires $A_p$ at both ends
to lie in $[3/5,17/20]$, since $4\theta<1/20$.

We give details of the averaging estimate for the retained edges.
For any one of the events defining $c_p,e_p$, let $Z_A(v)$ be its
conditional probability after reading a set $A$ of bits. In a
random order $\pi$ denote these posteriors by $Z_j$ after $j$ steps,
and put $T_Z=\sum_{j=1}^t(Z_j-Z_{j-1})^2$. The bounded martingale
has $\Pr(T_Z\ge3r)\le2^{-r}$ for positive integers $r$. Indeed at
any stopping time the conditional expected sum of future squared
increments is at most one by orthogonality. Stop on accumulating
two more units, with overshoot at most one. Each such stop has
conditional probability at most $1/2$; reaching $3r$ requires at
least $r$ stops. Thus $\mathbb E_{v,\pi}\exp(cT_Z)=O(1)$ for a small
absolute $c>0$. Jensen's inequality and a union bound over fewer
than $t^2$ events give, outside a set of vertices of probability
$O(t^{-3})$,
\[
                 \max_Z\mathbb E_\pi T_Z(v)\le C\log t .
\]

Fix a vertex $v$ outside this exceptional set. Let $\mathcal J(v)$
be the disjoint two-element exchange pairs of retained edges there.
For every such posterior we have
\begin{equation}\label{eq:delete}
 \sum_{J\in\mathcal J(v)}\mathbb E_R
           |Z_R(v)-Z_{R\setminus J}(v)|^2\le C\log t .
\end{equation}
To see this, delete the two indices one at a time in a fixed order,
using $(a+b)^2\le2a^2+2b^2$. For the first deletions the sum is
bounded, at fixed $k$, by
\[
 \mathbb E_R\sum_{j\in R}|Z_R(v)-Z_{R\setminus\{j\}}(v)|^2
       =k\mathbb E_\pi |Z_k(v)-Z_{k-1}(v)|^2 .
\]
The same bound handles second deletions when the first index was
absent. When it was present, remove it first and bound by the
corresponding expression at $k-1$ times
$\binom{t}{k-1}/\binom tk\le1$. Here the second indices are distinct,
so after dropping the restriction that the first index be absent
from the smaller set, the sum still uses each second index at most
once. Averaging over the range of $k$ proves \eqref{eq:delete},
since its length is comparable to its largest index.

For a retained edge of exchange pair $J$, the posteriors at the
two endpoints agree after deleting $J$ from $R$. If $R$ meets $p$
the two scores $a_p$ are both zero; otherwise their difference is
bounded by $C/\tau$ times the sum of the changes of the two
posteriors on deletion at the two ends. Apply \eqref{eq:delete}
and Cauchy--Schwarz over at most $t$ edges. For each $p$ in the
transition interval at $v$, the contribution from deletions at
$v$ is at most $C\sqrt{t\log t}/\tau$ to the sum of absolute
weight differences. Sum over the transition pairs and vertices,
using their expected count after \eqref{eq:pair-deficit}. Edges
touching exceptional vertices contribute $O(t^{-2})$ to
$\mathcal V(n)/t$ by the trivial bounds on degrees and $n$.
This proves the lemma.
\end{proof}

\subsection{Summing the paired incidences}

\begin{proof}[Proof of Theorem~\ref{thm:endpoint}]
Set $\theta=K^{-2}$ and $\tau=t^{-1/8}$. All preceding parameter
conditions hold for sufficiently large $t$. The second term in
Lemma~\ref{lem:variation} is $DK^7t^{-1/4}=o(D\theta)$,
and the second assertion
of Lemma~\ref{lem:local-pairs} gives $O(MD\theta)$ exceptional
vertex-coordinate incidences, which we call errors. Normalize by
\[
 \omega(v)=\frac d{\max(n(v),d/2)},\qquad
 f(v)=1-\frac{\omega(v)n(v)}d .
\]
Thus $1\le\omega(v)\le2$, $0\le f\le1$, and
\[
 \mathbb E f=O(D/(t\theta^2\tau)),\qquad
 \mathcal V(\omega)+\mathcal V(f)=O(D\theta)
\]
by \eqref{eq:pair-deficit} and the $O(1/t)$ Lipschitz constants.

For $K\le u\le2K$ let $l(w)$ be $w$ truncated to $[-u,u]$.
We claim
\begin{equation}\label{eq:paired-offset}
   d\,\mathbb E[(1-f)Yl(W)]\le O(uD\theta).
\end{equation}
At each vertex the factor $d(1-f)=\omega(v)\sum_p w_p(v)$ can be
replaced by the sum of $\omega(v)w_p(v)$ over \emph{incident colours}
in these pairs, at total cost $O(MuD\theta)$ before division by
$M$. Indeed a pair has exactly one incident colour unless its bits
agree, and every positive pair with equal bits gives an error.

For an edge $e$ of colour $i$ put $s_e(v)=\sum_{p\ni i}w_p(v)$
at each end. The resulting edge sum has terms
\[
          \omega(v)s_e(v)l(W(v))-\omega(w)s_e(w)l(W(w)).
\]
For $h_e\ge2$ the difference of the two truncated offsets is
nonpositive. Thus the cost of unequal multipliers is at most $u$
times their absolute difference. The variation of $\omega$ has already
been bounded. To compare $s_e$ at the two ends, take either endpoint
with $s_e(v)>0$, interchanging their names if necessary. The
unique contributing pair $p=\{i,j\}$ has $A_p(v)>2/3$. On an
ordinary edge exchanging $p$ its score is unchanged. On any edge
with $2\theta h_e<1/6$, we have $A_p(w)>1/2$, so no other pair
at $i$ can contribute at $w$. If $j$ did not flip, exactly one
end has equal bits on $p$, giving an error at coordinate $i$
there. Such edges number $O(MD\theta)$ since a colour occurs at
most once at each vertex. This also accounts for every edge with
$h_e=1$ and a positive multiplier at either end. In all other
cases with $h_e\ge3$ the difference of the $s_e$ is $O(\theta h_e)$,
by the score bound in Lemma~\ref{lem:variation} and the Lipschitz
cutoff, or trivially when $2\theta h_e\ge1/6$.
Now \eqref{eq:exceptional-edges} proves \eqref{eq:paired-offset}.

It remains to remove the truncation and account for $f$. Choose
$u\in[K,2K]$ in the lattice $\mathbb Z-t/2$ such that the sum of
the variations of the three indicators of
\[
              C_0=\{|W|\le u\},\quad
              C_+=\{W\ge u\},\quad C_-=\{W\le-u\}
\]
is $O(D/K)$. Such a choice exists: summed over the possible $u$,
each edge contributes at most a constant times $|2-h_e|$, and we
use \eqref{eq:exceptional-edges}. An increase of $W$ from right
to left is always by one lattice step. Consequently, on each edge,
\begin{align*}
 l(W(v))-l(W(w))
    &\le (2-h_e)\mathbf1_{\{v,w\in C_0\}},\\
 (W-l(W))(v)-(W-l(W))(w)
    &\le (2-h_e)\sum_{\pm}\mathbf1_{\{v,w\in C_\pm\}} .
\end{align*}
For a decrease, these inequalities just discard nonpositive
contributions when crossing a boundary.

For any function $F$ of $W$, summing the differences of $gF$ over
directed edges and dividing by $M$ gives
$d\mathbb E[gYF(W)]+\mathbb E[gWF(W)]$. The last term is
nonnegative for $g\ge0$ and either $F=l$ or $F=W-l(W)$.
For $F=l$ take $g=f$, using the smaller endpoint weight and paying
at most $u\mathcal V(f)$ for the difference of weights. For the
other function take $g=1$. We get
\begin{align*}
 d\mathbb E[fYl(W)] &\le J(f\mathbf1_{C_0})+u\mathcal V(f),\\
 d\mathbb E[Y(W-l(W))]&\le J(\mathbf1_{C_+})+J(\mathbf1_{C_-}).
\end{align*}
Each $J$ on the right is bounded above by $CD/K$ by \eqref{eq:weighted-cut}.
For the middle region use $\mathcal V(f\mathbf1_{C_0})\le
\mathcal V(f)+\mathcal V(\mathbf1_{C_0})$ and
$(D+2K)\mathbb E f=o(D/K)$ since $D\le K$.
On the tails use $\Pr(|W|\ge K)=O(D/K^2)$ and
$\mathbb E[|W|\mathbf1_{\{|W|\ge K\}}]=O(D/K)$.
Finally $uD\theta=O(D/K)$. Adding these bounds to
\eqref{eq:paired-offset} gives $d\mu=d\mathbb E[YW]=O(D/K)$.
Since $t\mu=2t^2(\bar r-N/4)/N$, the consequences follow by
considering $D\le K$ and $D>K$ separately.
\end{proof}

For comparison, the construction of Section~\ref{sec:interp} with
$j=1$ has $N=2^b(1+b(b+1)/4)$ and $r-N/4=2^b/8$. It gives
$(r-N/4)t^2/N\to2$ with $2\log(2N)-t=4\log t+O(1)$.
The order of the least gap allowing this scale of surplus is still
open between $(\log t)^{1/6}$ and $\log t$.

\subsection{A sharp order of gap for the two-degree case}
\label{sec:two-degrees}

For the degrees occurring in the original paired construction we
can determine the order of the gap. No condition on the locations
of the full and empty pairs is needed; indeed no pairing is assumed.

\begin{theorem}\label{thm:two-degrees}
Let $t=2d$ and suppose every degree is $d$ or $d+1$. With $D$ as
in Theorem~\ref{thm:endpoint}, for any fixed $C>0$ and all sufficiently large $t$,
\[
                D\le C\log t\quad\Longrightarrow\quad
                t\mu=O_C(D/\log t).
\]
Thus in this class a surplus $\bar r-N/4=\Omega(N/t^2)$ requires
$2\log M-t=\Omega(\log t)$. The example with $j=1$ attains this
order, including after passage to the bipartite double cover:
there $D=2\log t+O(1)$, so for instance $C=3$ suffices.
\end{theorem}

\begin{proof}
Here $\mu$ is the fraction of vertices of degree $d+1$, called
high vertices. Every edge has $h_e\le2$, and all edges at a high
vertex have $h_e=1$. Suppose $D\le C\log t$ and $\mu\ge t^{-2}$,
the other case being immediate. Choose a shore of $B$ with at least
half the high vertices, name it left, and let $A$ be the set of
high vertices on it. Put $p=|A|/M\ge\mu/2$.

For a probability law $f$ on the vertices write $q_f$ for the
probability of a one given the prefix and the next index.
Choose a uniform step among \emph{all} $t$ steps of a uniform
order, independently of the walk below. Expectations include this
randomization. Let
$q$ denote the probability under the uniform vertex law. Charging
all steps early with edge masses $\min(f(v),f(w))$ gives
\begin{equation}\label{eq:smoothing-charge}
 t\,\mathbb E_f\beta(q_f)
 \le \frac{L-d}{4}+H_t\mathbb E_f|X|
                 +\frac14\sum_{vw}|f(v)-f(w)|.
\end{equation}
Indeed every edge succeeds with probability at least $1/2$ and
$\sum_v f(v)d_v\ge d$; use the weighted calculation preceding
\eqref{eq:weighted-cut}, retaining $\beta$. In particular
$t\,\mathbb E\beta(q)=O(D)$ since $(d+1)\mu=P=O(D)$ by
\eqref{eq:slack}.

\paragraph{Smoothing a rare set.}
Let $f_0$ be uniform on $A$. Take a walk with probability $1/(2t)$
of moving along each incident edge and the remaining probability
of staying put. Its symmetric transition matrix $P_0$ has diagonal
at least $1/2$. Write $f_j$ for its law at time $j$. For some
$0\le j<\lceil\sqrt t\rceil$, $f=f_j$ satisfies
\[
             \sum_{vw}|f(v)-f(w)|=O(t^{3/4}\sqrt{\log t}).
\]
To verify this, write $\mathcal H$ for Shannon entropy in bits. For
one step from $a$ to $b=P_0a$ the entropy increase is
\[
 \sum_{v,w} (P_0)_{vw}a(w)\log\frac{a(w)}{b(v)}
 \ \ge\ \frac1{2t\ln 2}\sum_{vw\in E(B)}
                         (\sqrt{a(v)}-\sqrt{a(w)})^2 .
\]
In fact $x\ln(x/y)-x+y\ge(\sqrt x-\sqrt y)^2$, with zero terms
interpreted by limits. At each $v$ the mean squared distance of
$\sqrt{a(w)}$ from $\sqrt{b(v)}$ is at least its variance under
row $v$ of $P_0$. Keeping only pairs involving the holding term
in the pairwise formula for variance gives the displayed constant.
The total increase is at most $L-\mathcal H(f_0)=\log(1/p)=O(\log t)$.
Choose a step with at most the average increase and apply Cauchy--Schwarz,
using $\sum_{vw\in E(B)}(\sqrt{a(v)}+\sqrt{a(w)})^2\le2t$.

\paragraph{Transferring the bit predictions.}
Couple the initial and final strings by this walk. Their bitwise
difference mask $Z$ has at most $2\lceil\sqrt t\rceil$ ones, so
$\mathcal H(Z)=O(\sqrt t\log t)$. Let $q_0=q_{f_0}$. Then
\[
 \mathbb E(q_0-q_f)^2=O((\log t)/\sqrt t),\qquad
 \mathbb E_{f_0}(q_0-q)^2=O((\log t)/t).
\]
In the first expectation the two predictions are evaluated on
their own prefixes, using the same order and step. To see the
first estimate, condition both predictions further on $Z$.
For each string, the sum over steps of the expected binary relative
entropies from the refined predictions to the original ones equals
the mutual information of that string with $Z$, by the chain rule
at fixed order. This is at most $\mathcal H(Z)$. Binary relative
entropy in bits is at least $2(x-y)^2/\ln2$ for parameters $x,y$
(by the second derivative in $x$). The two refined predictions
coincide unless the next position lies in the mask, since each
prefix together with $Z$ determines the other prefix. This proves
the first estimate. For the second apply the same chain rule to
the divergence of the two string laws, at most $\log(1/p)$ by
conditioning on $A$.

By \cite[eq.~(3.2)]{JX}, $\beta(x)$ bounds a positive constant
times the squared distance to $\{0,1/2,1\}$ from below. From
\eqref{eq:smoothing-charge} and the two estimates, the mean squared
distance of $q_0$ to that set is $O(t^{-1/4}\sqrt{\log t})$.
Thus, with $\delta=t^{-1/10}$, except with probability $o(1)$
under $f_0$, $q_0$ is within $\delta$ of the set and
$|q_0-q|\le\delta$. Now $\mathbb E_{f_0} q_0=(d+1)/t$ while
$\mathbb E_{f_0}h_2(q_0)\le L/t\le1/2+o(1)$. Hence the mass near
$1/2$ is at most $1/2+o(1)$, and the mean forces mass at least
$1/4-o(1)$ near one. In particular the event
\[
             E=\{q_0\ge1-\delta,\ q\ge1-2\delta\}
\]
has probability at least $1/4-o(1)$ under $f_0$.

At a node let $p_*$ be the conditional proportion in $A$, defining
$q_0=0$ at nodes disjoint from $A$. Every vertex of $A$ with next
bit one has a distinct neighbour in the same node with next bit
zero, because that edge has $h_e=1$. Thus $1-q\ge p_*q_0$.
On $E$, $\beta(q)\ge c(1-q)\log t$ for an absolute $c>0$ when
$t$ is large. Returning to uniform vertices gives
\[
 O(D)\ \ge\ t\,\mathbb E\beta(q)
 \ \ge\ c t\log t\,\mathbb E[p_*q_0\mathbf1_E]
 =c t\log t\,p\,\mathbb E_{f_0}[q_0\mathbf1_E] .
\]
The last expectation is bounded away from zero, proving the result.
\end{proof}

\section{Which restrictions prevent the sharp surplus?}
\label{sec:restricted}

For $t=2b$ we consider two restrictions separately. The first fixes
a pairing and requires that on every edge of colour $i$ the incident
colour sets $S,T$ satisfy
\begin{equation}\label{eq:mate}
             S\cup T\supseteq[2b]\setminus\{i^*\}.
\end{equation}
Call this the \emph{mate condition}. The second requires every degree
to be $b$ or $b+1$, with no rule for which colour may be missing.
Write $A_{\rm mate}(c)$ and $A_{\rm two}(c)$ for the respective
restrictions of the supremum in Section~\ref{sec:surplus}.
Neither definition requires the other restriction.

\subsection{Position-dependent cutoffs}

First impose both restrictions and take at most one vertex per
label. Assume that for every retained pattern of full and empty
pairs all orientations of the singleton pairs are retained. Write
$L(X,Y)$ for a lower pattern with full positions $X$ and empty
positions $Y$, and $H(A,B)$ for an upper one. The two position sets
in each pattern are disjoint, with $|X|=|Y|$ and $|A|=|B|+1$.

\begin{proposition}\label{prop:cutoffs}
For $b\ge2$ the nonempty families admitting the prescribed incidences
under \eqref{eq:mate} are exactly the following:
\begin{itemize}
\item retain $L(X,Y)$ iff $|Y|\le j$, and $H(A,B)$ iff $|A|\le j$,
for some $0\le j\le\lceil b/2\rceil$;
\item fix a position $p$ and retain $L(X,Y)$ iff $p\notin Y$,
and $H(A,B)$ iff $p\notin A$.
\end{itemize}
The second family has $t/\log N\to1$.
\end{proposition}

\begin{proof}
Let $\lambda,\eta$ indicate retention of lower and upper patterns.
An incident colour in a lower full pair $x$ cannot have its mate
missing. Its unique possible neighbour has pattern
$H(Y,X\setminus\{x\})$. Conversely the corresponding upper
singleton forces the lower neighbour, so
$\lambda(X,Y)=\eta(Y,X\setminus\{x\})$.
For fixed $Y$, changing one element of $X$ at a time shows that
$\lambda(X,Y)=f(Y)$ and $\eta(A,B)=f(A)$ for one indicator $f$.
An upper pattern with no singleton has $B=A^c$ and defines its
own value of $f(A)$. Each upper full position forces the lower
pattern obtained by deleting that position from $A$ and interchanging
the two position sets. Hence $f$ is downward closed.

For a lower singleton at $p\notin X\cup Y$ the upper neighbour
is forced if $f(Y\cup\{p\})=1$. Otherwise the only option is the
lower pattern with $X,Y$ swapped, using the mate deletion.
Thus the remaining necessary and sufficient condition is
\begin{equation}\label{eq:pattern}
  f(Y)-f(Y\cup\{p\})=f(X)-f(X\cup\{p\})
  \quad(X\cap Y=\varnothing,\ |X|=|Y|,\ p\notin X\cup Y).
\end{equation}
Indeed it pairs precisely the still unused singleton incidences by
the involution in Section~2.3. All prescribed edges have singleton
intersection. Equal matching sizes follow even without the pattern
assumptions: under \eqref{eq:mate}, for nonmates $i,j$ each $i$-edge
has exactly one end incident with $j$. The size of either class
therefore equals the intersection size of their endpoint sets.
The graph of nonmate relations is connected.

Nonemptiness gives $f(\varnothing)=1$. If some but not all
singletons are retained, take an absent $\{p\}$ and a present
$\{q\}$. With the added position $p$ in \eqref{eq:pattern}, comparison
with $\{q\}$ forces all singletons except $\{p\}$ to be present.
For a $k$-set $A$ avoiding $p$, $2\le k\le\lceil b/2\rceil$,
choose $x\in A$ and a $(k-1)$-set containing $p$ disjoint from $A$.
Comparison with $A\setminus\{x\}$, adding $x$, gives
$f(A)=f(A\setminus\{x\})$. This gives exactly the second family.

Otherwise, if no singleton is retained we have $j=0$. If all are
retained, let $k\ge2$ be the first incomplete level, if any. For
$2k\le b$ and fixed $p$, \eqref{eq:pattern} equates the values
of $f$ on all $k$-sets containing $p$: the disjointness graph on
$(k-1)$-sets outside $p$ is connected. Indeed two sets differing
by one exchange have a common disjoint neighbour. Comparing through
sets containing any two positions gives constancy on the level.
For the odd top level $b=2k-1$, the function
$X\mapsto f([b]\setminus X)$ on $(k-1)$-sets is constant across
each disjoint pair, again a connected graph. Thus the first
incomplete level is empty. Both displayed families satisfy
\eqref{eq:pattern}. In the second, the lower layer alone has size
$\binom{2b}{b}-\binom{2b-2}{b}=\Theta(4^b/\sqrt b)$.
\end{proof}

\paragraph{What changes without the mate condition?}
For distinct labels the higher sets $T$ first force every lower
neighbour $T^c\cup\{i\}$ for $i\in T$. If these exist, the remaining
incidences can be completed iff for each $i$ the disjointness graph
on
\[
 \{S\setminus\{i\}: S\in\mathcal L,\ i\in S,\
                               S^c\cup\{i\}\notin\mathcal H\}
\]
has a perfect matching. This is precisely the singleton-intersection
test after deleting $i$; different colours cannot prescribe the same
edge. Equal sizes must now be checked separately. For any fixed
pairing, if $L_j,H_j$ count the lower and upper vertices with $j$
full pairs, counting upper singleton and full incidences gives
\[
 (b+1-2j)H_j\le2jL_j,\qquad
 2jH_j\le(b-2j+2)L_{j-1}\quad(j\ge1).
\]
The sum of the slacks in the first inequality is exactly the number
of lower--lower edges omitting a nonmate: on such an edge precisely
one endpoint is full in the pair of its colour.

\begin{proposition}\label{prop:592}
Without \eqref{eq:mate}, there is a position-dependent family with
all singleton orientations and $(N,t,r)=(592,12,152)$ which is
neither family of Proposition~\ref{prop:cutoffs}.
\end{proposition}
\begin{proof}
Let $C=\{1,2,3\}$ and $D=\{4,5,6\}$. Keep all lower transversals
and all lower patterns with one full and one empty pair except
$(c,c+3)$ for $c\in C$ (full position first). Keep upper sets
with just one full position in $C$ and all other positions single.
There are $64+27\cdot16$ lower and $3\cdot32$ upper vertices.
Each position is full at 16 more vertices than it is empty, so
each of its two colours occurs at $(592+16)/2=304$ vertices.

Use the forced upper edges. Fix a colour $i$ in position $p$ and
let $W$ consist of the two positions in $D$ not congruent to $p$
modulo three. The unused lower labels full at $p$ have empty
position $y\in W$. Fix an order of the two colours in each pair.
According to the parity of the four singleton choices, take
$q=y-3$ for even parity and the other member of $W$ for odd
parity. From $S^c\cup\{i\}$ delete the colour at $q$ missing from
$S$. The target has pattern $(y,q)$ and singleton $i$ at $p$.
For each $q$ this is a bijection onto those targets: the three
unchanged positions determine the fourth choice by parity.
For $q=y-3$ the reversed pattern was deleted. For the two members
of $W$ both orders are used. Thus the remaining singleton incidences
are closed under mate deletion, which pairs them off. This gives
32 nonmate omissions per colour, 384 in all.
\end{proof}

\subsection{A sharp bound when only the mate can be missing}

\begin{theorem}\label{thm:mate}
For $4/3\le c<2$ we have
\[
                A_{\rm mate}(c)=\frac{h_2^{-1}(2/c-1)}{2c}.
\]
No restriction on the degrees, multiplicities of labels or singleton
orientations is needed. The same value holds for bipartite families.
\end{theorem}

\begin{proof}
The lower bound is Section~2.3. For the upper bound use the double
cover, $Y$ as before and $Z_i=2b_i-1$. Reveal entire pairs in a
fixed order. At a node with $s\ge2$ remaining pairs write $y_s$
for the conditional mean of $Y$; in the local calculations all
expectations are conditional on this node.

\paragraph{The conditional identities.}
Every unexposed $i$-edge stays in the node by \eqref{eq:mate}.
Its two ends have opposite values of $Y+Z_i$; off the endpoints
this quantity vanishes. Thus $\mathbb E Z_i=-y_s$, and for unexposed
nonmates $i,j$ we have $\mathbb E[(Y+Z_i)Z_j]=0$ since $Z_j$
is unchanged. By symmetry and connectivity, $\delta_s=\mathbb E[YZ_i]$
is the same for all remaining $i$ and
$\mathbb E[Z_iZ_j]=-\delta_s$ for nonmates.
The $\delta_s$ form a martingale in reveal order, by using a colour
of the last pair throughout. Initially $y_b=0$ and $\delta_b=\mu/b$.

For each remaining pair $a=\{i,i^*\}$ let $W_a=(Z_i+Z_{i^*})/2$.
Put $p_a=\Pr(W_a\ne0)$, $d_s=\delta_s+y_s^2$ and
$R_s=s(d_s)_+$. We have
\[
 \operatorname{Var}(W_a)=p_a-y_s^2,\quad
 \operatorname{Cov}(W_a,W_{a'})=-d_s\quad(a\ne a'),\quad
 \operatorname{Cov}(Y,W_a)=d_s.
\]
Nonnegative variance of the sum gives $d_s\le1/(s-1)$, hence
$0\le R_s\le2$ and, unconditionally, $\mathbb E y_s^2\le1/(s-1)$
as $\mu\ge0$.

For the next pair let $p=p_a$, $v=p-y_s^2$. The probability of a
full pair in the actual incident set is $(p+\delta_s)/2$.
Each such vertex requires two partners with a singleton, each of
which has capacity one. Thus $2p+\delta_s\le1$. When $R_s>0$,
put $q=\min(p,1/2)$; then $0<v\le q$ by the covariance identity
and $2p\le1+y_s^2$. The two singleton orientations are equiprobable.
The probabilities of the other two outcomes are $(p\pm y_s)/2$.
The conditional entropy $I$ of the reveal therefore satisfies
\[
 I\ge 1+h_2(p)-|y_s|\ge1+h_2(q)-2|y_s|.
\]
Here we used $h_2(u)\ge1-|2u-1|$ and, if $p>1/2$,
$1-h_2(p)\le2p-1\le y_s^2$.
Writing $\mathcal F_s^*$ for the information with $s$ pairs left,
projection on $W_a$ gives
\[
 \mathbb E[y_{s-1}^2\mid\mathcal F_s^*]-y_s^2
 =\mathbb E[(y_{s-1}-y_s)^2\mid\mathcal F_s^*]\ge d_s^2/v .
\]
By the martingale property of $\delta_s$ and
$R_{s-1}\ge(s-1)(\delta_{s-1}+y_{s-1}^2)$, for $R_s>0$,
$s\ge3$ and $0\le w\le1/v$ this gives
\begin{equation}\label{eq:mate-drift}
 \mathbb E[R_{s-1}-R_s\mid\mathcal F_s^*]
 \ge \frac{-R_s+(1-1/s)R_s^2w}{s}.
\end{equation}

\paragraph{A supporting line.}
Fix $x=h_2^{-1}(2/c-1)$ on the lower branch and put
$B=1/(x^2h_2'(x))$, $A=1/x+B h_2(x)$.
Then
\[
                    A-B h_2(q)\le 1/q\qquad(0<q\le1/2).
\]
Indeed $x<1/8$ since $h_2(x)\le1/2<h_2(1/8)$.
The derivative of $h_2(q)-h_2(x)-x h_2'(x)(1-x/q)$ has the sign
of $q^2 h_2'(q)-x^2 h_2'(x)$. The function $q^2h_2'(q)$ increases
past $1/8$ and then decreases, as its derivative has the sign of
$2\ln((1-q)/q)-1/(1-q)$. The only possible minima of the difference
are $x$ and $1/2$. It vanishes at $x$ and is positive at $1/2$,
since $x h_2'(x)<h_2(x)\le1/2$.

\paragraph{The entropy potential.}
Let $n_s$ be the node size, $z_s=(\log n_s)/s-1$,
$g(z)=(A-Bz)_+$ and $D_s=(R_sg(z_s)-1)_+$.
For the observed outcome of probability $\pi$, let $U=-\log\pi$.
Then $z_{s-1}-z_s=(1+z_s-U)/(s-1)$, with conditional mean of $U$
equal to $I$ and conditional second moment bounded absolutely
(there are at most four outcomes). Write $\Delta R=R_{s-1}-R_s$.
For constants depending only on $c$ we claim
\begin{align*}
 \mathbb E[D_{s-1}\mid\mathcal F_s^*]
 &\ge \left(1+\frac{\gamma}{s-1}\right)D_s\\
 &\quad-\frac{C}{s-1}\left(\frac1s+|y_s|+
               \sqrt{\mathbb E[(\Delta R)^2\mid\mathcal F_s^*]}\right),
 \qquad \gamma=\frac{2}{A+B}.
\end{align*}
This is immediate if $D_s=0$. Otherwise $-1\le z_s<A/B$.
Use $D_{s-1}\ge R_{s-1}(A-B z_{s-1})-1$ and expand the product.
The mixed increment is bounded in expectation by the last error
term by Cauchy--Schwarz. For the linear terms use
\eqref{eq:mate-drift} with $w=\min(A,1/q)$. Writing $r=1-1/s$,
their conditional expectation is at least
\[
 \frac{R_s}{s-1}\bigl(r^2 R_sg(z_s)w-rg(z_s)+B(I-1-z_s)\bigr).
\]
Using the entropy bound and $w\ge A-Bh_2(q)$, this is, up to
the first two errors, at least
\[
 \frac{R_s}{s-1}
     \bigl(R_s g(z_s)w-(A-Bh_2(q))\bigr)
 \ge \frac{R_sw}{s-1} D_s .
\]
The $1/s$ error inside the parentheses in the claim accommodates
replacing $1-1/s$ by one, since $R_s,g,w$ are bounded.
Now $R_s>1/(A+B)$ and $w\ge2$, proving the claim.

Finally $\mathbb E[\Delta R\mid\mathcal F_s^*]\ge-R_s/s$ even at
$R_s=0$. Expanding $R_{s-1}^2-R_s^2$ and summing yields
$\sum_{s=k+1}^b\mathbb E(\Delta R)^2=O(1+\log(b/k))$.
For $k=\lfloor\epsilon b\rfloor$ with fixed $0<\epsilon<1$, the
sum of the errors is $o_\epsilon(1)$ by Cauchy--Schwarz and
$\mathbb E y_s^2\le1/(s-1)$. Iteration gives
$\mathbb E D_k\ge\epsilon^{-\gamma}D_b-o_\epsilon(1)$, since
the product of the factors tends to $\epsilon^{-\gamma}$.
The left side is bounded independently of $\epsilon$ by $2(A+B)$.
Let $b\to\infty$, then $\epsilon\downarrow0$. We obtain $D_b=o(1)$.
As $R_b=\mu$ and $z_b=\log(2N)/b-1\to h_2(x)$, we get
$\limsup\mu\le x$, as required.
\end{proof}

\subsection{Two degrees with arbitrary omissions}
\label{sec:two-rate}

The next obstruction uses only the fact that every edge at a
high vertex changes a single coordinate. In particular it applies
even if there is no fixed pairing compatible with the labels.

\begin{theorem}\label{thm:two-rate}
Put $J(z)=h_2(z)/(2(1-z))$ on $[0,1/2]$, $Q(z)=J(z)/z$ for
$z>0$, and $\ell=1/c$. For $1<c<2$,
\[
 A_{\rm two}(c)\le
 \frac{\ell-1/2}{2c\,\bigl(Q(J^{-1}(\ell))-1\bigr)}
 < A(c).
\]
In particular the upper bound at $c=3/2$ is $0.05157414870\ldots$,
strictly below $1/18$. The theorem does not assert attainment.
\end{theorem}

\begin{proof}
Pass to a subsequence on which $\mu$ converges and write $\mu_0$
for its limit. Use the double cover with a uniform vertex, random
order and uniform step. Write $H$ for the event of degree $b+1$,
so $\Pr(H)=\mu$. In the prefix node let
\[
 p=\Pr(Y=1\mid\text{node}),\quad
 a=\Pr(Y=1,H\mid\text{node}),\quad
 d=\Pr(Y=-1,H\mid\text{node}),\qquad \rho=a+d.
\]
Let $q$ be the conditional probability of a one at the next
coordinate, given also its index. Take a further subsequence with
a limiting joint law of $(p,a,d,q)$, possible by compactness.

\paragraph{Constraints in the limit.}
The sum over all steps of the conditional mutual informations
between the next bit and the type $(Y,\mathbf1_H)$ is at most two
bits, by the chain rule at fixed order. Hence at a uniform step
the mean absolute errors in factoring the joint type and bit
probabilities into conditional marginals are $O(t^{-1/2})$ by
the binary divergence bound and Cauchy--Schwarz. Also
$\mathbb E[q\mid p,a,d]=1/2$ in the limit. Indeed at the node the
mean over next indices is the conditional mean of the fraction
of ones among the $s$ remaining bits. For a fixed vertex this
fraction under a uniform $s$-subset has mean within $1/t$ of
$1/2$ and variance at most $1/(4s)$, since the string has weight
$b-1,b$ or $b+1$. The mean absolute error tends to zero on
averaging $s=1,\ldots,t$. Testing against bounded continuous
functions of $(p,a,d)$ gives the stated conditional equality.

All high incidences stay in the node when their colour is next,
and the other endpoint is low. Factoring the probabilities as
above thus gives almost surely in the limit
\[
 aq\le(1-p-d)(1-q),\qquad d(1-q)\le(p-a)q.
\]
Let $f_p(q)=\min(pq,(1-p)(1-q))$. In the limiting law we have
\begin{equation}\label{eq:two-limit}
 \mathbb E\rho=\mu_0,\quad
 \mathbb E h_2(q)\le\ell,\quad
 \mathbb E[\rho h_2(q)]\le\mu_0\ell,\quad
 \mathbb E f_p(q)\ge(1+2\mu_0)/8 .
\end{equation}
The first entropy bound is the chain rule. For the second,
conditioning the predictions further on $H$ costs at most one
bit of information over all steps; the conditional string entropy
given $H$ is at most $\log(2N)$. More explicitly, at each node the
sum of the two nonnegative divergences from the predictions given
$H$ and $H^c$ to $q$, weighted by $\rho,1-\rho$, controls the
weighted squared prediction errors. Uniform continuity of entropy
therefore permits using $q$ in the limit. For the last bound there
are $(b+1)\mu$ edges with $h_e=1$ per vertex, and all other edges
have $h_e=2$. Thus the mean successful count per vertex per step
is $(m/4+(b+1)\mu/2)/t$, and the type factorization bounds it by
$\mathbb E f_p(q)+o(1)$.

\paragraph{An entropy bound within each node type.}
Condition in the limit on $(p,a,d)$, writing $I$ and $F$ for
the conditional averages of $h_2(q)$ and $f_p(q)$. Interchange
the two shores and complement the bit if needed to have
$p\ge1/2$. Put $u=1-p$. Averaging the incidence constraints gives
$\rho\le u$. For $\rho=0$ simply use $I\ge4F$. Otherwise the
constraints say
\[
     B:=\frac d{p-\rho+2d}\le q\le
     U:=1-\frac a{u-\rho+2a},\qquad
     B\le u\le1/2\le U .
\]
Interpret a vacuous lower or upper constraint as $0$ or $1$,
respectively. For $B\le u$ use $d(1-2u)\le u(p-\rho)$.
Replacing each $q$ by a mixture of the endpoints of its interval
$[B,u]$ or $[u,U]$ preserves the mean and $F$ and does not
increase entropy. A law on these three points with mean $1/2$ is
a mixture of mean-$1/2$ laws on $\{B,U\}$ and $\{u,U\}$.

On $\{u,U\}$ the mean of $f_p$ is $u/2$ and the mean entropy
is at least $J(u)$, by the chord from $u$ to $1$. On $\{B,U\}$
the mean of $f_p$ is $\rho/2$, since at both endpoints it equals
$a q+d(1-q)$. We claim that the mean entropy there is at least
$J(\rho)$. If an endpoint equals $1/2$, the law is concentrated
there and the entropy bound is immediate. Otherwise put
\[
 v=d/(p-\rho),\quad w=a/(u-\rho),\quad
 G(x)=(1+2x)h_2\bigl(x/(1+2x)\bigr),
\]
assigning zero to a vacuous $0/0$. Then $B=v/(1+2v)$,
$1-U=w/(1+2w)$. The mean entropy equals
\[
   \frac{G(v)+G(w)}{2(1+v+w)}
   \ge \frac{G(v+w)}{2(1+v+w)}
   =J\left(\frac{v+w}{1+2(v+w)}\right)\ge J(\rho).
\]
Indeed $G$ is concave by the perspective of binary entropy,
$G(0)=0$, and $v+w\ge\rho/(1-2\rho)$ since both denominators
are at most $1-2\rho$. The case $\rho=1/2$ forces a constant
$q=1/2$ and is already covered.

\paragraph{Combining the node types.}
The function $J$ increases from zero to one, and
$Q$ decreases to two. Moreover $K=Q\circ J^{-1}$ is convex on
$(0,1]$. Indeed,
\[
 2\ln2\, Q(z)=\int_0^1\left(\frac1{1-x+xz}+\frac1{1-xz}\right)\,dx .
\]
The integrand is decreasing for $0<z\le1/2$. Differentiation and
Cauchy--Schwarz give $QQ''\ge2(Q')^2$. Since $J=zQ$ and
$J'(z)=-\log z/(2(1-z)^2)>0$, this is just the sign condition
for $K''\ge0$.

In the mixture above, let $Z$ be $\rho$ or $u$ according to the
component. For $\rho>0$ we have
$\mathbb E[Z\mid p,a,d]=2F$ and $\mathbb E[J(Z)\mid p,a,d]\le I$.
Using $Z\ge\rho$ and $Q(Z)\ge2$, then Jensen and monotonicity,
gives
\begin{align*}
 I&\ge \mathbb E[2Z+Z(Q(Z)-2)\mid p,a,d]\\
  &\ge 4F+\rho\big(\mathbb E[K(J(Z))\mid p,a,d]-2\big)
   \ge 4F+\rho\big(K(I)-2\big).
\end{align*}
For $\rho=0$ omit the second term. If $\mu_0>0$, apply Jensen
again with weights $\rho/\mu_0$ and use \eqref{eq:two-limit}:
\[
 \ell\ge4\mathbb E F+\mu_0\big(K(\ell)-2\big)
       \ge 1/2+\mu_0\big(K(\ell)-1\big).
\]
The conclusion follows since the surplus coefficient tends to
$\mu_0/(2c)$, and $K(\ell)>2$ for $\ell<1$. The case $\mu_0=0$
is immediate.
\end{proof}

\section*{AI use and verification}
This manuscript builds on an earlier AI-assisted draft and research notes. The text is primarily AI-generated. Generative AI, including OpenAI GPT-6.3 Astra via Grok Build, was used extensively to develop constructions and proof arguments, draft and revise the manuscript, write the Python verification programs, and check arguments and finite examples. The computations check finite instances and numerical certificates; they do not establish the general proofs. The manuscript has not been peer reviewed or formally verified.

The ancillary directory \texttt{anc/} contains the finite checks.
Run \texttt{python3 -B verify\_all.py} there with Python 3.10 or
later. No program is needed for typesetting. The scripts
\texttt{check\_bounds.py} and \texttt{check\_lattice.py} use rational
arithmetic for the finite steps in Section~\ref{sec:quarter}.
The program \texttt{rs\_examples.py}
rebuilds the colour supports from the actual edges for all $2\le b\le9$,
$0\le j<b/2$, and for the 84-vertex example. The script
\texttt{check\_surplus.py} checks the positive supports, exact margins
and convolution inequalities for three finite mixed blocks. For $n=4$
it constructs integer flows for all tested outside offsets on these
supports, checking both margins after reweighting. It also builds
four small graphs with repeated labels using a two-colour
block and a directly checked kernel. The script
\texttt{check\_endpoint.py} verifies finite instances of the
sharpness family, the edge charges, the two-reveal and deletion
counts and the lattice truncations in Section~\ref{sec:endpoint}.
The script \texttt{check\_restricted.py} verifies the switching law
at small sizes, the padded examples and the finite claims about
cutoffs and the 592-vertex graph in Section~\ref{sec:restricted}.
The optional extended run of \texttt{verify\_all.py} brings coverage
to all admissible mixed blocks with $6\le b\le10$, all paired
examples with $2\le b\le11$, and the sharpness family through $s=5$
for explicit edge-by-edge checks.
The extended run requires substantial memory.

\end{document}